\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,microtype,needspace}
\usepackage[margin=29mm]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{18595C}
\usepackage[hypertexnames=false,colorlinks=true,allcolors=linkink,
  bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=4]{hyperref}
\hypersetup{pdfauthor={Daniel Kmita and Carlos Lizama},
  pdftitle={Mazur's rotation problem for separable real Banach lattices},
  pdfsubject={Geometry of Banach spaces and Banach lattices},
  pdfkeywords={Mazur's rotation problem, transitivity, Banach lattices, Hilbert spaces}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem*{aux}{Lemma}
\newtheorem*{main}{Theorem A}
\newtheorem*{cor}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathfrak h}
\newcommand{\D}{\mathcal D}
\newcommand{\id}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\title[Mazur's rotation problem for real Banach lattices]
 {Mazur's rotation problem for\\ separable real Banach lattices}
\author{Daniel Kmita}
\thanks{Daniel Kmita, Departamento de Matem\'atica, Universidade Federal de
Santa Catarina, Trindade, 88040-900 Florian\'opolis, SC, Brazil.
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}.}
\author{Carlos Lizama}
\thanks{Carlos Lizama (corresponding author), Departamento de Matem\'atica y
Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Las Sophoras 165,
Estaci\'on Central, Santiago, Chile.
\href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}.}
\date{}

\begin{document}
\begin{abstract}
We prove that a separable real Banach lattice is linearly isometric
to a Hilbert space whenever its surjective linear isometries act
transitively on the unit sphere. This answers Mazur's rotation
problem for lattice norms without assuming order continuity or
rearrangement invariance. The isometries need not preserve the
order, and measurable changes of sign need not act on the original
space. We therefore work on bands of measures in the dual, where
these sign changes are available. In infinite dimension we show
that transitivity forces a nontrivial one-parameter group of
isometries on the dual. We use the infinitesimal symmetries of
the dual to construct a Hilbert space representation and recover
the given norm by summable corrections. In particular, for
\(1\le p<\infty\), \(p\ne2\), we rule out every equivalent
transitive lattice norm on real \(L_p[0,1]\) with its usual order.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

How much of the geometry of a norm can one recover from the
symmetries of its unit sphere? In a real Hilbert space, a surjective
linear isometry can carry any unit vector to any other. Mazur asked
whether this property characterizes Hilbert space among separable
real Banach spaces. A positive answer would recover an inner product
from the action of the group on individual vectors. The difficulty
is to pass from this information about a single orbit to the
parallelogram law, an identity for \emph{every pair} of vectors.

We answer Mazur's question affirmatively for separable real Banach lattices.
Write \(S_X=\{x\in X:\|x\|=1\}\), and let \(G\) denote the group
of all surjective linear isometries of \(X\). We call the norm
\emph{transitive} if for each \(x,y\in S_X\) there is a \(T\in G\)
with \(Tx=y\).

\begin{main}
Let \(X\) be a separable real Banach lattice. If its norm is
transitive, then
\[
          \|x+y\|^2+\|x-y\|^2=2\|x\|^2+2\|y\|^2
                    \qquad(x,y\in X).
\]
\end{main}

By the Jordan--von Neumann theorem~\cite{JN}, we thus recover
the inner product inducing the given norm,
\(\langle x,y\rangle=(\|x+y\|^2-\|x-y\|^2)/4\).
The order enters through the lattice inequality
\(|x|\le |y|\Rightarrow\|x\|\le\|y\|\). We place no order
restriction on the isometries. In particular, they need not
preserve disjointness. We assume neither order continuity of the norm nor a
particular function space representation.

We give an application to renorming with a fixed order. We prove
the corollary at the \hyperref[corproof]{end of Section~\ref*{recovery}}.

\begin{cor}
For \(1\le p<\infty\), \(p\ne2\), the real space \(L_p[0,1]\)
with its usual order admits no equivalent transitive lattice norm.
\end{cor}

\subsection{Why the hypotheses matter}
Banach recorded Mazur's question in 1932 in the remarks on
Chapter~XI, \S5 of his monograph~\cite{Banach}. Mazur settled the
finite-dimensional case in 1938~\cite{Mazur38, Rand}. There
compactness permits one to average an inner product over the whole
isometry group. In infinite dimension this argument is generally
unavailable. Two results on Lebesgue spaces explain why separability and exact transitivity
both matter.

Consider \(1\le p<\infty\), \(p\ne2\). On the unit sphere of
\(L_p[0,1]\) with its usual norm, every orbit is dense. This
property is called \emph{almost transitivity}. Yet the constant
function \(1\) and a normalized indicator of a set of measure
\(1/2\) lie in different orbits. In fact, the Banach--Lamperti
description of isometries~\cite[Theorem~3.1]{Lamperti} yields
exactly two orbits, distinguished by whether the function has full
support modulo null sets~\cite[Section~1.5]{survey}.
In 1962 Pe{\l}czy\'nski and Rolewicz~\cite{PR} gave a
nonseparable example with a single orbit. For an uncountable set
\(I\), the lattice \(\ell_p(I,L_p[0,1])\) is transitive and fails
the parallelogram law \cite[Example~2.3]{BR}. Thus even within
Banach lattices, weakening either hypothesis changes the answer.

\subsection{What the order contributes}
Two lines of work are particularly relevant. The first describes
individual isometries. In 1994 Kalton and Randrianantoanina
\cite[Theorem~1.1]{KR} showed that on a real rearrangement-invariant
function space on \([0,1]\), outside the isometric \(L_2\) case,
the surjective linear isometries are weighted composition
operators. They preserve full support, so the same two test
functions already rule out transitivity. Our proof in
Section~\ref{zero} draws on their use of measure kernels and
randomization~\cite[Proposition~6.3 and Theorem~6.4]{KR}.

The second line of work detects Hilbert space geometry from a
single additional symmetry. Skorik and Zaidenberg~\cite{SZ} showed
that almost transitivity suffices in the presence of an isometric
reflection with a one-dimensional negative eigenspace. A lattice
atom supplies such a reflection by a change of sign on its band.
In 2002 Randrianantoanina~\cite{Rand} proved the Hilbert space
conclusion for almost transitive real spaces of dimension at least
three with a contractively complemented hyperplane.

These criteria leave a difficulty in the atomless case. Every
nonzero band is then infinite dimensional, so the order supplies
neither a rank-one band projection nor a band projection onto a
hyperplane. The norm may also lack rearrangement invariance.
We extend the Hilbert space conclusion to this setting by using
reflections in bands of arbitrary dimension. We need no prior
classification of the isometries.

We highlight a distinction about equivalent norms. Dilworth and
Randrianantoanina~\cite{DR} ruled out every equivalent almost
transitive norm on \(\ell_p\) for \(1<p<\infty\), \(p\ne2\).
Even on a separable Hilbert space, identifying a transitive
equivalent norm is a separate issue. Cabello S\'anchez~\cite{Wheeling}
showed that such a norm and its dual norm are twice G\^ateaux
differentiable away from zero. Theorem~A identifies the norm
itself under the lattice hypothesis. An isomorphism to a Banach
lattice alone gives no guarantee that the given norm is a lattice
norm. For a broader account of both the isometric and the
isomorphic questions, see Cabello S\'anchez, Ferenczi and
Randrianantoanina~\cite{survey}.

\subsection{Outline of the proof}
We first explain why the dual \(Z=X^*\) is useful. We can realize
\(X\) as a completion of continuous functions on a compact metric
space. Cutting a continuous function down to a measurable set can
take it outside \(X\). On the dual, the same operation restricts
a measure and always defines a contractive projection. We call
such a band projection a \emph{cut}. Each cut \(P\) gives an isometry \(I-2P\). We combine these sign changes with adjoints of
the original isometries.

In infinite dimension our first goal is to obtain a nontrivial
continuous family of symmetries on the dual. Let \(\HH\) denote the Lie algebra of
bounded infinitesimal rotations on \(Z\) that are continuous for
the pairing with its order continuous dual. Suppose \(\HH=0\).
We prove that the isometries then have matrices with finitely many
nonzero entries in each row and column. The central difficulty
is that a measure kernel may have a diffuse part invisible to its
diagonal. In Proposition~\ref{rect} we show that if the diagonal
of the conjugated cut \(T^{-1}M_BT\) vanishes on \(A\), then
\(M_BTM_A=0\), where \(M_E\) denotes restriction to \(E\). We use the resulting matrices to separate two
orbits on \(S_X\). This contradicts transitivity and proves
\(\HH\ne0\).

We next use the cuts commuting with all infinitesimal rotations.
They allow us to compare the actions of a conjugated sign on
functions and on measures. We obtain a Hilbert space representation
of the algebra generated by conjugates of continuous multipliers
and show that it preserves the operator norm. We still have to
recover the norm of each \emph{vector}. Strong approximation on
the Hilbert space alone gives no control of convergence in \(X\).
We overcome this difficulty by choosing successive corrections
with summable operator norms.

\subsection{Organization of the paper}
In Section~\ref{bands} we construct a common measure model for
a countable family of isometries and give a criterion for
membership in \(\HH\). In Section~\ref{zero} we construct the
kernels under the hypothesis \(\HH=0\), constrain the diagonals
of involutions and prove the zero-rectangle result.
In Section~\ref{matrices} we pass from kernels to matrices and
use their reflection groups to exclude \(\HH=0\).

In Section~\ref{cuts} we prove that every nonzero cut commuting
with \(\HH\) separates the vectors of \(X\), and we show how to
generate such cuts from smaller ones.
In Section~\ref{densities} we compare the two actions of a
conjugated sign and construct a real \(C^*\)-algebra with the
required operator norm. In Section~\ref{recovery} we give the
real form of the approximation lemma we need, prove Theorem~A
by summable corrections and deduce the corollary.

\section{Working in principal bands of the dual}\label{bands}

We first prove Theorem~A in finite dimension. For the zero
space the identity is immediate. In positive finite dimension the isometry group is
compact. Averaging any inner product over \(G\) with normalized
Haar measure gives an invariant inner product. Its norm is constant
on \(S_X\) by transitivity, so a rescaling recovers the given norm.

Henceforth \(X\) is infinite dimensional and \(Z=X^*\). All
pairings are real. By Mazur's differentiability theorem~\cite{Mazur}
the norm has a point of G\^ateaux differentiability on \(S_X\).
Transitivity and homogeneity give differentiability at every
nonzero \(x\). We denote its derivative by \(j(x)\). This is the
unique norm-one functional satisfying \(j(x)(x)=\|x\|\).

\subsection{Functions, measures and cuts}
We need measurable sign changes and a way to read identities
back in \(X\). We obtain both by choosing a dense lattice of
continuous functions and a band of measures that norms \(X\).

Choose a dense sequence \((x_n)\) in the unit ball of \(X\) and
normalize \(\sum_{n\ge1}2^{-n}|x_n|\) to obtain \(e\ge0\) of
norm one. Its principal ideal contains every \(x_n\), hence is
dense. Equip this ideal with the order-unit norm
\(\|v\|_e=\inf\{c\ge0:|v|\le ce\}\). Take the closed sublattice
generated in this norm by \(e\) and the \(x_n\).
The ideal is complete for this norm by completeness of \(X\) and
closedness of the positive cone. By the representation theorem for
AM-spaces with unit \cite{Kak} our sublattice is \(C(K,\R)\), with
\(K\) compact metrizable and \(e=1\). Its inclusion into \(X\) is
contractive with dense range. Restriction identifies \(Z\) with an
ideal of finite signed Borel measures on \(K\). Indeed, for
\(0\le a\in C(K)\), the continuous members of \([-a,a]\) are dense
in that order interval in \(X\), by truncation. Thus restriction
preserves absolute values. A measure dominated in modulus by the
variation of a member of \(Z\) defines a bounded functional by testing
on \(C(K)\). For \(x\in X\) take continuous approximants with summable
errors. Their pointwise limit, set equal to zero where undefined,
represents \(x\) in every \(L_1(|f|)\), \(f\in Z\), since the series
of absolute successive differences is integrable in every such
space. Linear operations, order and all pairings are thereby realized
on Borel representatives.

For \(a\in C(K,\R)\), multiplication \(M_a\) on \(C(K,\R)\)
extends to \(X\) with norm at most \(\|a\|_\infty\), since
\(|av|\le\|a\|_\infty |v|\). Its action on representatives is
ordinary multiplication, as is its adjoint action on measures.
Any two representatives obtained by summable approximation agree
in each \(L_1(|f|)\). Thus the Borel set where they differ is null
for every \(|f|\), \(f\in Z\). On a single band we take equivalence
only with respect to its generating measure.

We call a band projection \(P\) a cut and \(I-2P\) its band
sign. In the principal band
\(Z_\mu=\{f\in Z:f\ll\mu\}\) generated by a positive probability
measure \(\mu\in Z\) the cuts are restrictions to measurable sets.
The projection \(P_\mu\) is given by Lebesgue decomposition. On identifying
measures with their densities, write \(Y_\mu\) for the associate space
with norm
\[
 \|y\|_{Y_\mu}=\sup_{\|f\|_Z\le1,\ f\in Z_\mu}\int |y|\,d|f|.
\]
The two spaces are mutually associate. Both include bounded functions
and embed continuously into \(L_1(\mu)\). Completeness of \(Y_\mu\)
follows by Fatou's lemma. To identify its associate, restrict a
density acting on \(Y_\mu\) to \(X\), which maps contractively into
\(Y_\mu\). Testing on \(C(K)\) identifies the resulting measure.
The reverse inequality follows from the definition. In particular
the two spaces are norming for one another. In Sections~\ref{bands}--\ref{densities}
a prime denotes the transpose for the indicated dual pair. Continuity for
the pair means continuity for its weak topologies.

\subsection{A common band for countably many operators}
We say that a band \(F\subset Z\) \emph{norms} \(X\) if
\(\|x\|=\sup_{\|f\|\le1,\,f\in F}|f(x)|\) for every \(x\in X\).
In particular, vanishing on such a band implies vanishing in \(X\).

\Needspace{7\baselineskip}
\begin{lem}\label{normal}
Given a countable subgroup \(\Gamma\subset G\) and countably many
measures in \(Z\), one can choose \(\mu\) so that \(Z_\mu\) contains
these measures, norms \(X\), and \(P_\mu\) commutes with every \(T^*\),
\(T\in\Gamma\). The restrictions of \(T^*\) have transposes
\(T_\mu\) on \(Y_\mu\) extending \(T\). Both actions are isometric
and continuous for the weak topologies of the pair.
\end{lem}

\begin{proof}
\emph{Step 1. Uniform integrability.}
We first show that a bounded operator \(A\) from \(C(K)\) or
\(L_\infty\) into \(L_1\) of a finite measure takes the unit ball
into a uniformly integrable set. Otherwise there are disjoint sets
and unit vectors whose images have integrals of their absolute
values over the respective sets bounded below by a positive constant.
Indeed choose a subsequence of sets of decreasing measure and remove
all later sets, making the losses summably small on each previously
chosen image. Test against functions \(h_i\) of modulus at most one
supported on these disjoint sets. Then \(\|A^*h_i\|\ge c>0\), yet
all finite signed sums of the \(A^*h_i\) have norm at most \(\|A\|\).
This contradicts
\[
 \mathbb E\Big\|\sum_i\epsilon_i f_i\Big\|
 \ \ge\ c_0\Big(\sum_i\|f_i\|^2\Big)^{1/2}
\]
for independent signs and finite families in the dual of the domain.
For measures this follows by applying Khintchine's inequality to
densities with respect to the sum of their variations, then Minkowski's
inequality. On the dual of \(L_\infty\) restrict to a common finite
partition preserving at least half the norm of each functional, using
uniform approximation of test functions by simple functions. The
restricted dual is a finite \(\ell_1\) space.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. A countably additive pairing.}
Fix \(T\in\Gamma\). For \(0\le g\in Z\) and bounded Borel \(u\) there is
\(v\in L_1(g)\) such that
\begin{equation}\label{radon}
 \int u\,dT^*(hg)=\int vh\,dg\qquad(h\in L_\infty(g)).
\end{equation}
Indeed the left side for \(h=\id_D\) is bounded in modulus by
\(\|u\|_\infty\sup_{\|x\|_\infty\le1,\ x\in C(K)}
\int_D|Tx|\,dg\). By Step~1 applied to \(x\mapsto Tx\)
into \(L_1(g)\), this bound tends to zero as \(g(D)\to0\).
Thus the finitely additive function of \(D\) on the left is
countably additive and absolutely continuous with respect to \(g\).
The Radon--Nikodym theorem gives \(v\), first for indicators.
Linearity and uniform approximation give \eqref{radon}.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Constructing the measure.}
We start with the variations of the prescribed measures and of a countable
norming family for \(X\). For each member \(g\) add all
\(|T^*(\id_Dg)|\) with \(T\in\Gamma\) and \(D\) in a countable
generating Boolean algebra. Iterate countably many times and form a
strictly positive linear combination of the resulting family converging
in \(Z\), normalized to be a probability \(\mu\). For a \(\mu\)-null
set \(A\), the function \(v\) in \eqref{radon} with \(u=\id_A\)
integrates to zero over the generating algebra, hence vanishes.
Thus \(T^*(hg)\ll\mu\) for bounded \(h\). Summing the defining
series for \(\mu\) in \(Z\) gives \(T^*(h\mu)\ll\mu\) as well.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. Invariance of the band and its complement.}
For general \(f\ll\mu\) in \(Z\) approximate \(\id_A\) by continuous
\(0\le x_n\le1\) converging almost everywhere for \(\mu+|T^* f|\).
Then \(\int h Tx_n\,d\mu=\int x_n\,dT^*(h\mu)\to0\) for every
bounded \(h\). For \(\rho=df/d\mu\), uniform integrability in
\(L_1(|f|)\) gives
\[
   \sup_n\int_{\{|\rho|>M\}} |Tx_n|\,d|f|\ \longrightarrow\ 0
     \qquad(M\to\infty).
\]
Taking \(h=\rho\id_{\{|\rho|\le M\}}\) and then letting \(M\) increase
shows \((T^*f)(A)=\lim_n\int Tx_n\,df=0\).
Using inverses gives invariance onto. For the decomposition into the
band and its disjoint complement write the blocks of \(T^*\) as
\(\left(\begin{smallmatrix}A&B\\0&D\end{smallmatrix}\right)\).
Since \(A\) is onto, changing signs before and after applying \(T^*\)
gives \(\|(w+Bz,Dz)\|=\|(w-Bz,Dz)\|\) for all \(w,z\).
Thus \(w\mapsto\|(w,Dz)\|\) has period \(2Bz\). Its values at
integer multiples of \(2Bz\) would be unbounded if \(Bz\ne0\).
Hence \(B=0\). This last argument applies to any surjective
linear isometry that maps a band onto itself.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 5. Constructing the transpose.}
For \(y\in Y_\mu\), formula \eqref{radon} holds with \(u=y\) and
\(0\le g\in Z_\mu\). Indeed \(h\mapsto y\,dT^*(hg)/d\mu\) is
bounded from \(L_\infty(g)\) to \(L_1(\mu)\). By uniform integrability
the truncation errors on \(\{|y|>n\}\) tend to zero uniformly for
\(\|h\|_\infty\le1\). Use closedness of \(L_1(g)\) in
\(L_\infty(g)^*\). Denote the representative for \(g=\mu\)
by \(T_\mu y\). For \(f\in Z_\mu\), the representative for
\(g=\mu+|f|\) agrees with it by testing on bounded multiples
of \(\mu\). Testing with \(df/dg\) gives
\[
       \int T_\mu y\,df=\int y\,dT^*f,\qquad f\in Z_\mu.
\]
Testing also on sign multiples of \(|f|\) gives
\(\|T_\mu y\|_{Y_\mu}\le\|y\|_{Y_\mu}\). Testing on vectors of \(X\) gives the
extension property. Applying the same estimate to the inverse
gives isometry and surjectivity.
\end{proof}

By an \emph{enlargement} we mean a choice in Lemma~\ref{normal}
for a larger countable subgroup and a measure dominating the old
one in the sense of absolute continuity. We may include the measures
from any countable list of previous choices. If \(\mu\ll\tilde\mu\),
then the old band corresponds to the cut
\(\{d\mu/d\tilde\mu>0\}\). Its associate embeds isometrically by
extension by zero. Each member of the old subgroup commutes with
this cut in the enlarged representation and restricts to its old
action, by the transpose identity. We make no such assertion for
new group elements. Measurable signs extend by one.

\subsection{Infinitesimal rotations and the dual pairing}
Let \(Z_n^\sim\) be the order continuous dual of \(Z\). A functional
belongs to \(Z_n^\sim\) precisely when it is represented on every
principal band by a member of the associate. For necessity apply order
continuity to indicators times the generating measure, then truncate
densities. For sufficiency a decreasing net tending to zero lies
eventually in a principal band. On a finite measure space the essential
infimum of such a net is realized by a decreasing sequence of its
members, by applying the countable sup property to rational sublevel
sets. For each rational level, one can choose countably many sublevel
sets whose union has maximal measure by taking finite unions with
measures approaching the supremum. Directedness lets us replace
the selected indices by an increasing sequence of upper bounds.
The resulting densities decrease to zero almost everywhere.
Dominated convergence on that sequence also controls the net,
by applying it to the absolute value of the representing function. In particular \(X\subset Z_n^\sim\),
and \(T^*\) is continuous for \(\sigma(Z,Z_n^\sim)\) by enlarging a
given band using Lemma~\ref{normal}. Band signs have the same property.
In particular, for a Borel sign \(s\) and \(x\in X\), \(sx\) denotes
the element of \(Z_n^\sim\) obtained by transposing multiplication by
\(s\) on \(Z\). It need not belong to \(X\).

We call \(L\) an \emph{infinitesimal rotation} if it is bounded on
\(Z\), continuous for \(\sigma(Z,Z_n^\sim)\), and \(\exp(tL)\) is
an isometry for every \(t\in\R\). The inverse is \(\exp(-tL)\).
Write \(\HH\) for the set of these operators. The exponential
product formula gives closure under addition. Norm limits stay in
\(\HH\) because \(Z_n^\sim\) is norm closed in \(Z^*\) and the
exponential is norm continuous. If \(L,H\in\HH\), then
\(e^{tL}He^{-tL}\in\HH\). Differentiating at zero gives
\([L,H]=LH-HL\in\HH\). Thus \(\HH\) is a real Lie algebra.
The adjoints of \(G\) and all band signs normalize it by conjugation.

\Needspace{7\baselineskip}
\begin{lem}\label{lift}
Let \(A\) be a bounded operator on \(Z\) continuous for
\(\sigma(Z,Z_n^\sim)\). If \((Aj(x))(x)=0\) for every \(x\in S_X\),
then \(A\in\HH\).
\end{lem}
\begin{proof}
If \(f(x)=\|f\|\) for \(x\in S_X\), then \(f=\|f\|j(x)\) by
smoothness. Hence \(\|(I+tA)f\|\ge\|f\|\) for every real \(t\).
By Bishop--Phelps~\cite{BP} this holds for all \(f\in Z\).
For \(n>|t|\|A\|\) the inverse of \(I-tA/n\) exists and is
contractive. Passing to the limit in \((I-tA/n)^{-n}\) gives
contractivity of \(\exp(tA)\) for both signs of time. These
operators are therefore surjective isometries.
\end{proof}

We record how to use the criterion on a single band.
Suppose \(L\) on \(Y_\mu\) has a
bounded transpose on \(Z_\mu\), and both signs of \(L\) are limits
in the pairings of finite sums of \(c(W-I)\), with \(c\ge0\), where
\(W'\) extends by the identity off the band to an isometry of \(Z\).
Then \(A=L'P_\mu\), extended by zero off the band, belongs to
\(\HH\). Indeed \(A\) is continuous for the pairing because
\(Y_\mu\) extends by zero to \(Z_n^\sim\). Each transposed sum
evaluated at \(j(x),x\) gives a nonpositive number. Taking both
limits gives \((Aj(x))(x)=0\) and Lemma~\ref{lift} applies.

\section{The case of zero infinitesimal action}\label{zero}
Our aim in this section is to prove Proposition~\ref{rect}.
We need two preliminary facts. Lemma~\ref{kernel} gives finite
signed measures as rows of the operators. Lemma~\ref{angle}
then confines the diagonal of each involution to a countable set.
The exceptional set in either statement may depend on the operator.

Assume for now that \(\HH=0\). On a norming band as in
Lemma~\ref{normal} let \(\mathcal V\) be the group generated by
\(T_\mu\), \(T\in\Gamma\), and all measurable signs. We write
\(M_B\) for multiplication by \(\id_B\) and \(S_B=I-2M_B\).
Fix once and for all a Borel embedding \(\iota\) of \(K\) into
Cantor space with Borel image. The finite partitions \(\mathcal P_n\)
induced by successive levels of cylinders separate points and
generate the Borel sets. We call their cells cylinders and functions
constant on some \(\mathcal P_n\) dyadic. We use Borel versions
of measurable functions and sets.

\subsection{Norming pairs and kernels}
We shall first test sign changes on vectors bounded away from
zero. To apply Lemma~\ref{lift}, we must return to the pair
\(x,j(x)\) for an arbitrary \(x\in S_X\). The following
approximation allows us to keep the vector close to \(x\)
while averaging the functional in norm.

\Needspace{7\baselineskip}
\begin{aux}[Approximation of norming pairs]
For \(x\in S_X\) and \(0<\delta<1/2\), there are \(u\in X\),
\(u\ge\delta^2 e\), and \(g\in Z\) with \(\|g-j(x)\|\le\delta\)
such that \(g\) is a norm limit of averages of \(s j(u)\) over
Borel signs \(s\) satisfying
\[
                 \|su-x\|_{Z_n^\sim}\le\delta+2\delta^2 .
\]
\end{aux}
\begin{proof}
Put \(f=j(x)\) and \(F(v)=\||v|\vee\delta^2 e\|\).
This continuous convex function satisfies
\(\|v\|\le F(v)\le\|v\|+\delta^2\). Hence \(F-f\ge0\) and
\(F(x)-f(x)\le\delta^2\). Ekeland's variational principle~\cite{Eke}
gives \(y\) within \(\delta\) of \(x\) minimizing
\(F(v)-f(v)+\delta\|v-y\|\). The convex sum rule yields
\(0\in\partial F(y)-f+\delta B_Z\), where \(B_Z\) is the closed
unit ball. Choose \(g\in\partial F(y)\) with \(\|f-g\|\le\delta\).
For \(u=|y|\vee\delta^2e\), \(m=j(u)\) is positive by uniqueness.
Write \(u_t=|y+th|\vee\delta^2e\) for \(h\in C(K,\R)\).
For \(0<t<a\), lattice convexity gives \(0\le u_t\le u+t(u_a-u)/a\).
The subgradient inequality and differentiability of the norm at \(u\)
then give \(g(h)\le m((u_a-u)/a)\). Let \(a\downarrow0\), using
domination by \(|h|\). The scalar directional derivative equals
\(\operatorname{sgn}(y)h\) on \(E=\{|y|>\delta^2\}\) and is
bounded above by \(|h|\) elsewhere. Applying this also to \(-h\) gives
\[
  \left|g(h)-\int_E\operatorname{sgn}(y)h\,dm\right|
                  \le\int_{K\setminus E}|h|\,dm .
\]
Thus \(g=\alpha m\) with a Borel version satisfying
\(|\alpha|\le1\) and \(\alpha=\operatorname{sgn}(y)\) on \(E\).
Round \((1+\alpha)/2\) on a uniform grid to approximate \(\alpha\)
uniformly by averages of signs preserving its values on \(E\).
The corresponding averages of \(sm\) converge to \(g\) in \(Z\).
Each such sign satisfies \(|su-y|\le2\delta^2 e\), giving the claim.
\end{proof}

\Needspace{7\baselineskip}
\begin{lem}\label{kernel}
Every \(V\in\mathcal V\) has measurable rows of finite signed measures
\(k_V(t,ds)\), with measurable variation, in the sense that for every
bounded Borel \(x\)
\[
 Vx(t)=\int x(s)k_V(t,ds)\quad\text{for almost every }t.
\]
For each null set \(B\), \(|k_V|(t,B)=0\) almost everywhere.
\end{lem}

\begin{proof}
\emph{Step 1. A pointwise constraint from the global pairing.}
Let \(U\) be a global isometry of \(Z\) restricting to \((V')^{-1}\),
obtained by taking the corresponding word on \(Z\). Both \(U\) and
its inverse are continuous for the order continuous pairing. Put
\(H=U|_{Z_\mu}\). For \(u\in X,\ u\ge\varepsilon e\), and a fixed
sign \(s\), we have \(\langle su,sj(u)\rangle=\|u\|\).
The pair \(((U^{-1})'(su),U(sj(u)))\) has the same pairing and
the same norms. Its restrictions to the band are \(V(su)\) and
\(H(sP_\mu j(u))\), since \(U\) commutes with \(P_\mu\).
If their product were negative on a set of positive measure,
changing the sign of the measure there would increase the global
pairing while preserving the norms. Hence
\[
          V(su)\,H(sP_\mu j(u))\ge0\quad\text{a.e.}
\]
Here and below we identify measures on the band with their densities.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. Proportionality on the set of infinite variation.}
Let \(D\) be the set where \(\sum_{C\in\mathcal P_n}|V\id_C|\)
increases to infinity. At a point of \(D\) write
\(a_C=V(\id_Csu)\), \(b_C=H(\id_CsP_\mu j(u))\).
For almost every such point \(\sum|a_C|\to\infty\).
Indeed, on any region where these sums are bounded by \(M\),
\(|V(hsu)|\le M\|h\|_\infty\) for dyadic \(h\).
The inequality extends to bounded measurable functions by bounded
almost everywhere approximation, weak continuity in the pair and
weak closedness of order intervals. In particular, for a dyadic
sign \(w\) take \(h=w/(su)\), which has modulus at most
\(1/\varepsilon\). We obtain \(|Vw|\le M/\varepsilon\) for
all such signs off a single null set, since they are countable.
Maximizing over signs at each level contradicts the definition of \(D\).

With \(u,s\) fixed, the two arrays are additive under refinement and
\((a\cdot\epsilon)(b\cdot\epsilon)\ge0\) for every sign vector on
every level off a common null set. Moreover there is a subsequence
along which both Euclidean norms are bounded, almost everywhere,
with the subsequence allowed to depend on the point. Indeed the
integrals of these norms are bounded by Khintchine's inequality,
the continuous inclusions into \(L_1\), and the norm bounds on
all signed sums. Fatou's lemma applied to
\(\|a\|_2+\|b\|_2\) gives a finite lower limit almost everywhere.
For the rest of this step we fix one such point, so no measurable
selection of a subsequence is involved.

Put \(R_n=\max(\|a\|_1,\|b\|_1)\) and choose signs \(d_n\)
attaining the maximum in one coordinate. Pass to a further
subsequence so that
\((a\cdot d_n,b\cdot d_n)/R_n\to(\alpha,\beta)\) with
\(\max(|\alpha|,|\beta|)=1\). For any fixed dyadic sign \(w\)
and real \(\lambda\), take \(n\) large enough that \(R_n\ge|\lambda|\)
and \(w\) is constant on the cells at level \(n\). Choose independent
signs of respective means
\((1-|\lambda|/R_n)w+\lambda d_n/R_n\).
The covariance of the two signed sums is bounded in modulus by
\(4|\lambda|\|a\|_2\|b\|_2/R_n\to0\).
The two means tend to \(a\cdot w+\lambda\alpha\) and
\(b\cdot w+\lambda\beta\), respectively. Taking expectations of
the nonnegative product and using the covariance bound yields
\[
 (a\cdot w+\lambda\alpha)(b\cdot w+\lambda\beta)\ge0
                 \qquad(\lambda\in\R),
\]
where the constant terms do not change on refinement. If
\(\alpha=0\) all \(a\cdot w=0\), an impossibility. If \(\beta=0\)
all \(b\cdot w=0\). Otherwise the two linear factors have the same
root and \(\alpha\beta>0\). Comparing each dyadic sign with the
constant sign thus gives, at the point under consideration,
\begin{equation}\label{proportional}
             b_C=c a_C\quad\text{for every cylinder }C,\qquad c\ge0 .
\end{equation}
Here \(c=\beta/\alpha\), which can be zero.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Vanishing of the commutator.}
For a dyadic set \(A\) and any \(B\subset D\) put \(P=VM_AV^{-1}\)
and \(L=[P,M_B]\), where \([S,T]=ST-TS\). Set
\(v=V(su)\) and \(h=H(sP_\mu j(u))\). Then
\(Pv=V(\id_A su)\) and \(P'h=H(\id_A sP_\mu j(u))\).
Using \eqref{proportional} for \(A\) and \(K\) gives
\[
  \langle h,Lv\rangle
    =\int_B\big((P'h)v-h(Pv)\big)\,d\mu=0.
\]
Apply the preceding approximation lemma with \(x\in S_X\).
Replacing \(su\) by the restriction of \(x\) in the second entry
costs at most \(\|L\|(\delta+2\delta^2)\), since \(\|h\|\le1\).
We can now average the first entry, pass to the norm limit
\(H(P_\mu g)\) and then let \(\delta\downarrow0\). Thus
\[
      \langle H(P_\mu j(x)),LVx\rangle=0\qquad(x\in S_X).
\]
For \(A_0=L'P_\mu\), extended by zero on the complementary band,
this reads \((U^{-1}A_0Uj(x))(x)=0\). The extension is continuous
for the order continuous pairing, since \(L\) acts on \(Y_\mu\).
Lemma~\ref{lift} now gives \(U^{-1}A_0U\in\HH\), so \(L=0\).

It follows that each \(P\) commutes with every cut on \(D\) and
on that band acts as multiplication by an indicator. To see this,
put \(g=P\id_D\). For \(E\subset D\), commutation gives
\(P\id_E=\id_Eg\). If \(|g|>\|P\|+\varepsilon\) on a nonnull
\(E\), the norm inequality for \(\id_E\) fails. Thus \(g\) is
bounded. We pass from simple functions to bounded ones by uniform
approximation, then to all functions on the band by weak truncation.
Finally \(P^2=P\) gives \(g^2=g\). The resulting
indicators for a partition are disjoint and sum to one there.
Since \(V\id_A=P V1\), the variation sums on \(D\) equal \(|V1|\),
a contradiction unless \(D\) is null.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. Realization of the rows.}
For each remaining point, the values of \(V\id_C\) give a bounded
functional on the locally constant functions of Cantor space.
Use zero on cells disjoint from the Borel image. Extension by
continuity and Riesz representation give a finite signed measure.
Variation on cylinders is measurable by refinement, and measurability
on Borel sets follows by the monotone class theorem. On sets where
the output row variations are bounded by a fixed integer, the row
formula passes from dyadic functions to bounded Borel functions
by bounded convergence in the pairings and the functional monotone
class theorem. Exhaust the output space by these sets.
Here a Borel function on Cantor space acts on the input by
restriction along \(\iota\). For each fixed Borel set null for
\(\iota_*\mu\), testing its intersections with
all cylinders shows that the row restricted to it vanishes off
a null set of outputs. In particular the rows are concentrated on
\(\iota(K)\) almost everywhere, by applying this to its complement.
\end{proof}

\subsection{The diagonal of an involution}
We specify a convention for limits. On the band write \(Y=Y_\mu\),
\(F=Z_\mu\). If \(x_n\to x\) weakly for the pair, and \(b_n\to b\)
almost everywhere with a common uniform bound, then
\begin{equation}\label{product}
                   b_n x_n\longrightarrow b x
                      \quad\text{weakly for the pair}.
\end{equation}
For \(f\in F\), \(fx_n\to fx\) weakly in \(L_1\) by testing against
bounded functions. Uniform integrability then gives
\(\int |b_n-b|\,|fx_n|\,d\mu\to0\), by splitting where
\(|b_n-b|\) exceeds a fixed positive threshold and letting the
threshold decrease to zero. Testing \(x_n-x\) against \(bf\)
now gives \eqref{product}.

For generator arguments we use the full pair \(Z_n^\sim,Z\).
A member of \(Y\) extends by zero to the first space, which norms
\(Z\) since it contains \(X\). We write \(z\) for an element of
the complementary band in \(Z_n^\sim\), that is, a functional
vanishing on \(Z_\mu\). Each local sign, and each conjugate of a
local sign by a word of \(\mathcal V\), acts isometrically on
\(Z_n^\sim\) when extended by the identity off the band. For a
conjugate, use a global lift of the word, the sign extended by
one and the inverse lift. The two lifts cancel on the complement.

Call a bounded operator \(L\) on \(Y\) \emph{dissipative} here if
it is continuous for the pair and
\[
          \|\exp(tL)x+z\|\le\|x+z\|
                  \qquad(x\in Y,\ z\text{ off the band},\ t\ge0).
\]
Such operators form a norm closed convex cone by the product formula.
In particular, if \(W\) acts isometrically after extension by the
identity and is continuous for the pair, then \(W-I\) is dissipative.
Indeed the Poisson expansion
\[
 \exp(t(W-I))x+z=e^{-t}\sum_{k\ge0}\frac{t^k}{k!}(W^kx+z)
\]
is a convex average for \(t\ge0\).
The inequality passes to uniformly bounded limits for which all
powers converge in the pairings on fixed vectors. This follows
from the exponential series and lower semicontinuity of the norm
in the full pair. If both signs of \(L\) are dissipative then
its transposed extension by zero belongs to \(\HH\), since
\(Z_n^\sim\) norms \(Z\). Thus \(L=0\).

\Needspace{7\baselineskip}
\begin{lem}\label{angle}
For \(R\in\mathcal V\) the diagonal \(d(t)=k_R(t,\{t\})\)
satisfies \(|d|\le1\) almost everywhere. If \(R^2=I\),
then \(d\in\cos(\pi\mathbb Q)\) almost everywhere.
\end{lem}
\begin{proof}
\emph{Step 1. The diagonal as a limit of contractions.}
For a measurable set \(B\), put \(P=M_B\), \(P_C=M_{B\cap C}\),
\(A_n=\sum_{C\in\mathcal P_n}P_C R P_C\). Its norm is at most
one by averaging over cell signs on both sides with the same sign
and compressing. First suppose the row variations of \(R\) on \(B\)
are bounded by \(l\). For a uniformly bounded sequence \(u_n\) supported on \(B\)
and converging almost everywhere to \(u\), we have
\[
 A_n u_n\to\id_B d u,\qquad PRP u_n\to PRP u
\]
almost everywhere with uniform bounds. For the first limit remove the
atom at the output point in its decreasing cell. For the second use
dominated convergence in each row, by the null-set property.
These are also limits in the pairings. On \(E\subset B\),
lower semicontinuity gives
\(\|\id_Ed\|_Y\le\liminf_n\|A_n\id_E\|_Y\le\|\id_E\|_Y\).
Taking \(E=\{t\in B:|d(t)|>1+\varepsilon\}\) shows that \(E\)
is null. We exhaust \(K\) by the sets of bounded row variation.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. Powers of a product of reflections.}
Suppose \(R^2=I\). Write \(Q_C=RP_CR\),
\(W_C=(I-2Q_C)(I-2P_C)\). For \(j\ge1\) let
\[
 F_j(\sin^2\theta)=\frac{1-\cos(2j\theta)}{1-\cos(2\theta)},
 \qquad G_j(\sin^2\theta)=\frac{\sin(2j\theta)}{\sin(2\theta)}
\]
with the polynomial extensions given by the Chebyshev identities.
Putting \(D_C=(P_C-Q_C)^2\), we have
\[
 W_C^{\pm j}-I=-2F_j(D_C)D_C\ \pm\ 2G_j(D_C)(Q_CP_C-P_CQ_C).
\]
Indeed the half-sum of \(W_C,W_C^{-1}\) equals \(I-2D_C\)
and their half-difference equals \(2(Q_CP_C-P_CQ_C)\). The
Chebyshev identities apply since \(W_C\) commutes with its inverse.
For \(\eta=\pm1\), \(L_n=\sum_C(W_C^{\eta j}-I)\) is dissipative
by the Poisson expansion and the extension of the sign words.
With \(H_n=P F_j(I-A_n^2)\), \(K_n=A_n G_j(I-A_n^2)\), summing
the displayed formula gives
\[
 L_n=-2(H_n+RH_nR-RH_nA_n-H_nA_nR)+2\eta(RK_n-K_nR).
\]
To see the summation explicitly, \(D_C\) commutes with \(R,P_C,Q_C\)
and equals \(I-(P_C RP_C)^2\) on \(P_CY\). Thus
\(\sum_C F_j(D_C)P_C=H_n\) and
\(\sum_C F_j(D_C)Q_CP_C=RH_n A_n\). The remaining products follow
by conjugation by \(R\), and
\(\sum_C G_j(D_C)Q_CP_C=RK_n\). All bounds are uniform in \(n\)
for fixed \(j\), since \(\|A_n\|\le1\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Passing to a dissipative limit.}
We still work on a set \(B\) of bounded row variation.
For \(Px,PRx\) bounded, each power of \(L_n\) on \(x\) converges
in the pairings to the corresponding power with \(A_n\) replaced
by \(M_{\id_B d}\). Indeed after reducing \(R^2\), the operations
between the first and last cuts are just \(PRP,A_n\) and identities,
so the two convergence assertions above apply successively.
An outer \(R\) is weakly continuous. The exponential inequality
therefore holds at \(x\) for
\[
 \begin{gathered}\mathcal L(a,b)=-2(M_a+RM_aR-RM_{da}-M_{da}R)+2[R,M_b],\\
 a=\id_B F_j(1-d^2),\quad b=\eta\id_B dG_j(1-d^2).\end{gathered}
\]
To dispense with the bounds intersect \(B\) with the sets where
the row variation, \(|x|\) and \(|Rx|\) are at most \(l\).
Let \(l\to\infty\) in the powers by \eqref{product}, then in the
exponential series. This proves dissipativity for all \(B\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. Excluding irrational angles.}
On the set where \(\theta/\pi\) is irrational, \(\theta=\arccos d\),
we have \(a_j=F_j(1-d^2)>0\) and
\[
       \frac{|dG_j(1-d^2)|}{a_j}
                  =|\sin\theta|\,|\cot(j\theta)|.
\]
The supremum over \(j\) is infinite by density of the multiples
of \(\theta\) modulo \(\pi\).
Fix an integer \(m\ge1\). For each measurable subset \(D\)
of this set we form a partition according to the first \(j\)
for which \(|dG_j|>m a_j\) and the sign of \(dG_j\), where
\(G_j\) is evaluated at \(1-d^2\).
Choose \(\eta\) to give a common sign \(\sigma\) and weight each
piece by \(1/|dG_j|\). Positive simple approximations from below,
first on finitely many pieces with truncated weights, give a
dissipative \(\mathcal L(a,\sigma\id_D)\) with
\(0\le a\le\id_D/m\). Indeed the two multipliers remain uniformly
bounded and \eqref{product} applies again. Letting \(m\to\infty\)
in norm for both signs shows \([R,M_D]=0\). As in
Lemma~\ref{kernel}, \(R\) must act by multiplication on the
irrational region. There the multiplier squares to one, and agrees
with \(d\) by the cylinder test. This proves the assertion.
\end{proof}

\subsection{Recovering the zero rectangles}
The diagonal of \(T^{-1}M_BT\) records only the part of a row that
returns to the original point. We first exclude atoms for which this
return is missing. We then use random cuts to detect the remaining
diffuse part. Both arguments use \(\HH=0\).

\begin{aux}[Bounded powers]
Let \(P,Q\) be projections such that \(I-2P\) and \(I-2Q\) are
isometries. If \(w\in PY\) and \(PQw=0\), then \(Qw=0\). The same
holds with \(P,Q\) interchanged. In particular,
\(PQ=0\) implies \(QP=0\), and \((PQP)^2=0\) implies \(QP=0\).
\end{aux}
\begin{proof}
Set \(V=(I-2Q)(I-2P)\). Then \(Vw=-w+2Qw\) and \(VQw=-Qw\).
Consequently \(V^nw=(-1)^n(w-2nQw)\), so \(Qw=0\).
Apply this also to \(V^{-1}\) with the projections interchanged.
For the last assertion take \(u\in PY\). The assumption gives
\(PQ(PQu)=0\), hence \(Q(PQu)=0\). Applying the interchanged
assertion to \(Qu\) gives \(PQu=0\), and applying the first assertion
to \(u\) gives \(Qu=0\).
\end{proof}

\Needspace{7\baselineskip}
\pdfbookmark[3]{Proposition 3.3. The zero rectangle}{rectangle}
\begin{prop}\label{rect}
Assume \(\HH=0\). Let \(T\in\mathcal V\), and let \(A,B\) be
measurable subsets of \(K\). If the diagonal of \(T^{-1}M_BT\) vanishes almost everywhere on \(A\),
then \(M_B T M_A=0\).
\end{prop}
\begin{proof}
We separate the argument into two parts. In Steps~1--3 we
exclude point masses by following a single graph through a
refining partition. In Steps~4--6 we use the absence of point
masses to control random cuts and obtain a commuting operator.
The bounded powers lemma then yields the conclusion.

\smallskip\noindent
\pdfbookmark[4]{Step 1. Localization and the reverse rows}{rectStep1}
\emph{Step 1. Localization and the reverse rows.}
Write \(P=M_A\), \(N=M_B\), \(Q=T^{-1}NT\) and \(R=I-2Q\).
For any measurable \(D\) let \(Q(D)=T^{-1}M_DT\). Its rows are
defined by linearity from \(I\) and \(I-2Q(D)\). Such rows are unique
off a null set, by testing on the countable cylinder algebra.
Lemma~\ref{angle} applied to \(I-2Q(D)\) places the diagonal of
\(Q(D)\) in \([0,1]\). Since \(Q=Q(D)+Q(B\setminus D)\) for \(D\subset B\),
the hypothesis holds for each fixed subset \(D\) of \(B\). The
exceptional set may depend on \(D\).

We may first intersect \(A\) with
\(\{s:|k_{T^{-1}}|(s,K)\le l\}\) and \(B\) with
\(\{t:|k_T|(t,K)\le l\}\). Denote the resulting sets by \(A_l,B_l\).
For each \(x\in Y\), first \(M_{A_l}x\to Px\) in the pairings.
By continuity of \(T\) and \eqref{product},
\(M_{B_l}TM_{A_l}x\to NTPx\) in the same topology. It therefore
suffices to prove the conclusion for each localized rectangle.
Keep the notation \(A,B,P,N,Q,R\) for a fixed localized rectangle.
The operators
\[
                    C_+=NTP,\qquad C_-=PT^{-1}N
\]
map bounded inputs to bounded outputs with supremum norm bound \(l\).
They preserve almost everywhere convergence of uniformly bounded
sequences. Indeed, almost every row gives zero variation to the
fixed exceptional set of the sequence, so rowwise dominated convergence
applies.

For fixed \(D\subset B\), the row of \(Q(D)\) at almost every \(s\in A\) is
the finite signed measure
\[
           E\longmapsto\int_D k_T(t,E)\,k_{T^{-1}}(s,dt).
\]
The row bounds justify integration of the measures and give total
variation at most \(l^2\). In particular \(M_DT\id_E\) is
bounded, so the row formula for \(T^{-1}\) applies to this input.
To identify the row, test first on
cylinders \(E\), discard their common exceptional set and then
use uniqueness of finite measures. In particular we may now take
\(E=\{s\}\). The function \((t,s)\mapsto k_T(t,\{s\})\) is jointly
measurable, being the limit of
\(\sum_{C\in\mathcal P_n}\id_C(s)k_T(t,C)\).
For each cylinder \(C\), the diagonal for \(D=B\cap C\) is zero
almost everywhere on \(A\). Since there are only countably many
such \(D\), we can impose these equalities simultaneously.
Thus for almost every \(s\in A\) the signed measure
\(\id_B(t)k_T(t,\{s\})\,k_{T^{-1}}(s,dt)\) is zero. Thus
\begin{equation}\label{reverse}
 |k_{T^{-1}}|\bigl(s,\{t\in B:k_T(t,\{s\})\ne0\}\bigr)=0
                           \quad\text{for a.e. }s\in A .
\end{equation}

\Needspace{5\baselineskip}
\pdfbookmark[4]{Step 2. Extracting a single graph}{rectStep2}
\smallskip\noindent\emph{Step 2. Extracting a single graph.}
The atoms in \(A\) of the rows with output in \(B\) can be listed
on countably many measurable graphs \(s=\tau(t)\), \(t\in B'\subset B\).
For instance, embed \(K\) as a Borel subset of \([0,1]\). In each
variation measure restricted to \(A\), take the quantiles at positive
rational levels below its mass. The distribution functions at rational
endpoints are measurable in \(t\), hence so are the quantiles.
Each jump contains a rational level in its interior. Retain the
points of \(A\) of positive atomic mass and discard repetitions.

Fix one graph and put \(b(t)=k_T(t,\{\tau(t)\})\ne0\).
If \(E\) is null, then \(\tau^{-1}(E)\) is null by
Lemma~\ref{kernel}. For \(C\in\mathcal P_n\) put
\[
 D_C=B'\cap\tau^{-1}(C),\qquad P_C=M_{A\cap C},\qquad
 Q_C=T^{-1}M_{D_C}T.
\]
Thus \(Q_C=Q(D_C)\) in the notation of Step~1.
Define
\[
        W_n=\sum_C M_{D_C} T P_C,\qquad
        Z_n=\sum_C P_C T^{-1}M_{D_C}.
\]
We claim that \(W_n\) and \(Z_n\) are contractions. Indeed, for independent symmetric signs
\(\epsilon_C\), the product
\((\sum_C\epsilon_C M_{D_C})T(\sum_C\epsilon_C P_C)\)
is a contraction and its mean is \(W_n\). Reverse the factors and
use \(T^{-1}\) for \(Z_n\).

Let \(a_n\to a\) and \(b_n\to b_0\) almost everywhere, with both
sequences uniformly bounded. The outputs below are uniformly
bounded by the localized row estimates, and
\begin{equation}\label{moving}
 W_n a_n\longrightarrow Wa=\id_{B'} b\,(a\circ\tau),
 \qquad Z_n b_n\longrightarrow0\qquad\text{a.e.}
\end{equation}
For the first limit, define the output to be zero off \(B'\).
For \(t\in B'\) the cell containing \(\tau(t)\) decreases to
that point. The variation in the cell away from the point tends
to zero, and \(a_n(\tau(t))\to a(\tau(t))\) almost everywhere on \(B'\).
For the second limit, at \(s\in A\) the integration sets decrease
to \(\{t\in B':\tau(t)=s\}\), which has zero reverse variation by
\eqref{reverse}.

The formula for \(W\) defines a contraction on \(Y\). For bounded
inputs this follows by \eqref{moving} and lower semicontinuity in
the pair. For an arbitrary input \(y\) truncate \(|y|\), integrate
the absolute values of the outputs against \(|f|\), \(f\in F\), and
use monotone convergence and mutual association. The resulting
formula is independent of representatives since \(\tau\) pulls null
sets back to null sets. Moreover \(W\) is
continuous for the pair. Its transpose sends \(f\) to the density
of the push-forward of \(\id_{B'}bf\,d\mu\) by \(\tau\).
This measure is absolutely continuous, and the integral of \(|y|\)
against its variation is at most
\(\int |Wy|\,|f|\,d\mu\le\|y\|_Y\|f\|_F\).

\Needspace{5\baselineskip}
\pdfbookmark[4]{Step 3. Excluding the graph}{rectStep3}
\smallskip\noindent\emph{Step 3. Excluding the graph.}
Set
\[
 K_n=Z_nT=\sum_C P_C Q_C,\qquad L_n=T^{-1}W_n=\sum_C Q_C P_C,
 \qquad V_C=(I-2Q_C)(I-2P_C).
\]
Each \(V_C\) extends isometrically by the identity off the band.
The Poisson expansion for \(\exp(t(V_C^{\pm2}-I))\) and the
product formula show that \(H_n^\pm=\sum_C(V_C^{\pm2}-I)\)
are dissipative. Squaring \(I-2P_C-2Q_C+4Q_CP_C\) and using
\(P_C P_E=Q_C Q_E=0\) for \(C\ne E\) gives
\begin{equation}\label{quadratic}
 \begin{aligned}
 H_n^+&=4(K_n-L_n)-8(K_nL_n+L_nK_n)+16L_nK_nL_n,\\
 H_n^-&=4(L_n-K_n)-8(K_nL_n+L_nK_n)+16K_nL_nK_n.
 \end{aligned}
\end{equation}
For example, \(K_nL_n=\sum_C P_CQ_CP_C\) and
\(L_nK_nL_n=\sum_C Q_CP_CQ_CP_C\). Hence \(\|H_n^\pm\|\le40\)
independently of the partition.

Weak convergence alone would not give convergence of powers.
We track two coordinates on which each factor has a row estimate.
First fix
\(x\in Y\) with \(Px,NTx\) bounded. For a vector \(y\), record
\((a,d)=(Py,NTy)\). The exact recursions are
\begin{equation}\label{recursion}
\begin{array}{c|cc}
 \text{vector}&P(\cdot)&NT(\cdot)\\ \hline
 K_ny=Z_nd & Z_nd & C_+ Z_nd\\
 L_ny=T^{-1}W_na & C_- W_na & W_na .
\end{array}
\end{equation}
Induction on the length of any fixed word starting at \(x\) now
gives uniform bounds in \(n\) for the two recorded coordinates
and almost everywhere convergence to the coordinates obtained by
replacing \(K_n,L_n\) by \(0,T^{-1}W\), respectively. Indeed if the
current coordinates converge to \(a,d\), then \eqref{moving} and the
localized row bounds give limits \((0,0)\) for the first row and
\((C_-Wa,Wa)\) for the second. For the full vector at the last
step use the first column of \eqref{recursion}, dominated convergence
in the pairings and, in the second row, weak continuity of the
outer \(T^{-1}\). By \eqref{quadratic}, for each integer \(k\ge1\),
\[
          (H_n^\pm)^k x\longrightarrow(\mp4T^{-1}W)^k x
                  \quad\text{in }\sigma(Y,F).
\]
For \(t\ge0\), the tail after degree \(m\) in either exponential
applied to \(x\) has norm at most
\(\|x\|_Y\sum_{k>m}(40t)^k/k!\), independently of \(n\).
We may therefore pass to the limit in the exponential series. Lower semicontinuity in the full pair
therefore gives the dissipative inequalities for \(\mp4T^{-1}W\)
at this \(x\), with arbitrary off-band coordinate \(z\).

For general \(x\), take \(A_i=A\cap\{|x|\le i\}\),
\(B_i=B\cap\{|Tx|\le i\}\), \(P_i=M_{A_i}\), \(N_i=M_{B_i}\).
Use the preceding argument on \(A_i,B_i\) with the graph restricted
to \(B'\cap B_i\cap\tau^{-1}(A_i)\). Its operator is \(N_iWP_i\).
All fixed powers of \(T^{-1}N_iWP_i\) on \(x\) converge in the
pairings to those of \(T^{-1}W\), by repeated use of
\eqref{product} and weak continuity of the fixed factors.
The operators \(T^{-1}N_iWP_i\) have norm at most one.
Passing to the limit in the exponential series gives the same
inequalities at every \(x\). Both signs of \(T^{-1}W\) are now
dissipative. Thus \(W=0\) by \(\HH=0\). Testing on \(\id_A\)
shows that \(B'\) is null. There are only countably many graphs,
so almost every row of \(T\) on \(B\) is diffuse on \(A\).

\Needspace{5\baselineskip}
\pdfbookmark[4]{Step 4. A uniform estimate for words}{rectStep4}
\smallskip\noindent\emph{Step 4. A uniform estimate for words on two copies of \(Y\).}
We now use diffuseness. A random cut of \(A\) will carry the
second coordinate, leaving the first on its complement. We shall
need a bound on the first coordinate that tends to one as the
probability of the cut tends to zero.
Give \(Y\oplus Y\) the maximum norm. For \(0<c<1\) set \(r=1-c\),
\(F_c=I-P+\sqrt r\,P\) and
\[
  E_c=\binom{F_c}{\sqrt c\,P},\qquad
  B_c=\begin{pmatrix}F_c&\sqrt c\,P\end{pmatrix},\qquad
  W_c=I+E_c(R-I)B_c .
\]
Since \(B_cE_c=I\) and \(R^2=I\), we have \(W_c^2=I\).
Introduce also the involutions
\[
        \Delta=\operatorname{diag}(I,-I),\qquad
        \Sigma_H=\operatorname{diag}(S_H,I)\quad(H\subset A).
\]
We claim that every finite word \(U\) in \(W_c,\Delta,\Sigma_H\)
satisfies the following estimate for all \(x\in Y\) and every
off-band coordinate \(z\).
\begin{equation}\label{comp}
      U(x,0)=(u,v)\quad\Longrightarrow\quad
                  \|u+z\|\le r^{-1}\|x+z\|.
\end{equation}
We estimate only the first coordinate. The constant must be
independent of the length of \(U\), since Step~5 uses words of
increasing length. In the proof of \eqref{comp}, however, we keep
\(c\) and \(U\) fixed while refining the partition.

\smallskip\noindent\textit{(a) Bounded intermediate coordinates.}
First let \(Px,NTx\) be bounded. For every
intermediate pair \((w,y)\) obtained from \((x,0)\), the functions
\(Pw,NTw,y\) are bounded and \(Py=y\). For the letter \(W_c\), put
\[
 q=NT B_c(w,y)=NTw+C_+\bigl((\sqrt r-1)Pw+\sqrt c\,y\bigr).
\]
Then \(q=Nq\) is bounded and the new pair is
\((w-2F_cT^{-1}q,y-2\sqrt c\,C_-q)\). The assertion follows from
\(PF_cT^{-1}q=\sqrt r\, C_-q\) and
\(NTF_cT^{-1}q=q+(\sqrt r-1)C_+C_-q\).
The other letters preserve the bounds because a change in \(w\)
is supported on \(A\) and bounded there.

\smallskip\noindent\textit{(b) The error for one letter.}
At level \(n\), form a random set \(D\) by including each
\(A\cap C\), \(C\in\mathcal P_n\), independently with probability
\(c\). Use the \emph{same} set \(D\) throughout the word. Define
\[
       J_n(w,y)=(I-P)w+r^{-1/2}M_{A\setminus D}w+c^{-1/2}M_Dy .
\]
We have \(J_n\Delta=S_DJ_n\), \(J_n\Sigma_H=S_{H\setminus D}J_n\)
and \(J_n E_c=I\). For \(Py=y\), putting
\(v_0=y/\sqrt c-Pw/\sqrt r\) gives
\[
    J_n(w,y)-B_c(w,y)=(M_D-cP)v_0 .
\]
Since \(J_n W_c=J_n+(R-I)B_c\), it follows that
\begin{equation}\label{intertwine}
 R J_n(w,y)-J_nW_c(w,y)
       =-2T^{-1}C_+\bigl((\id_D-c\id_A)v_0\bigr).
\end{equation}
In particular \(v_0\) here is a bounded deterministic function
supported on \(A\).

For almost every \(t\in B\), let \(\kappa_t\) be the restriction
of \(k_T(t,\cdot)\) to \(A\). The random variable
\(C_+((\id_D-c\id_A)v_0)(t)\) has mean zero and variance
\[
 cr\sum_{C\in\mathcal P_n}\left|\int_C v_0\,d\kappa_t\right|^2
 \le cr\|v_0\|_\infty^2\,|\kappa_t|(K)
                  \max_{C\in\mathcal P_n}|\kappa_t|(C).
\]
The maximum tends to zero. Otherwise the finitely branching tree
of cells would have an infinite branch with variations bounded
away from zero. Its intersection is empty or a singleton, contrary
to continuity from above and diffuseness. The expected absolute
value thus tends to zero, and the variable is bounded in modulus
by \(l\|v_0\|_\infty\) for every outcome.

\smallskip\noindent\textit{(c) Propagating errors through a word.}
We track the accumulated error in the form \(p_n+T^{-1}q_n\),
where \(Pp_n=p_n\), \(Nq_n=q_n\). Both functions are uniformly
bounded in \(n\) and in the outcome, with bounds allowed to depend
on the fixed word and on \(c\). We require
\(\mathbb E|p_n|,\mathbb E|q_n|\to0\) almost everywhere.
The error in \eqref{intertwine} has this form with \(p_n=0\).
Applying \(R\), or a possibly random sign \(S\) equal to one off
\(A\), transforms a pair of errors respectively into
\[
       (p_n,-q_n-2C_+p_n),\qquad
       (S p_n+(S-I)C_-q_n,q_n).
\]
Both transformations preserve the stated properties. For example,
at almost every \(s\in A\),
\[
 \mathbb E\big|((S-I)C_-q_n)(s)\big|
 \le 2\int_B\mathbb E|q_n(t)|\,|k_{T^{-1}}|(s,dt)\longrightarrow0 .
\]
This follows by the row bound and the null-set property applied to
the fixed exceptional set for convergence of \(\mathbb E|q_n|\).
The estimate for \(C_+p_n\) is identical with the roles reversed.
At each level there are only finitely many outcomes, so all
row identities used here hold simultaneously off one null set
over all levels and outcomes for the fixed word. This argument
allows the errors and subsequent signs to depend on the same cut.

Let \(\widehat U_n\) be the word on \(Y\) obtained by replacing
\(W_c,\Delta,\Sigma_H\) by \(R,S_D,S_{H\setminus D}\), respectively.
To see the induction explicitly, let \(U_j\) be the first \(j\)
letters in order of application, and write
\(h_j=\widehat U_{j,n}J_n(x,0)-J_nU_j(x,0)\), using
\(\widehat U_{j,n}\) for the corresponding product on \(Y\).
If the next letter
is \(V\) with replacement \(\widehat V\), then
\[
 h_{j+1}=\widehat Vh_j+(\widehat VJ_n-J_nV)U_j(x,0).
\]
The first term has the required error bounds by the two
transformations above. In the second term \(U_j(x,0)\) is deterministic, so part~(b) applies
even though \(\widehat V\) and \(h_j\) use the same cut.
Since \(h_0=0\), induction and addition of the errors give
\[
      \widehat U_n J_n(x,0)-J_n(u,v)=p_n+T^{-1}q_n .
\]

\smallskip\noindent\textit{(d) Recovering the first coordinate.}
We apply \(I-M_D\) and take expectations. The expected error tends
to zero in \(\sigma(Y,F)\). Indeed, the terms from
\((I-M_D)p_n\) and \(M_DT^{-1}q_n=M_D C_-q_n\) tend to zero
in the pairings by the local bounds and dominated convergence.
For the remaining term, test \(\mathbb E q_n\) against
\((T^{-1})'f\) for fixed \(f\in F\).
The cut \(I-M_D\) removes the term involving \(v\). Since
\(\mathbb E M_{A\setminus D}=rP\), we obtain
\(\mathbb E(I-M_D)J_n(u,v)=(I-P)u+\sqrt r\,Pu=F_cu\). Hence
\[
         \mathbb E(I-M_D)\widehat U_n J_n(x,0)
                       \longrightarrow F_cu\quad\text{in }\sigma(Y,F).
\]
For each outcome, \(\widehat U_n\) extends isometrically by the
identity off the band, and \(I-M_D\) extends contractively in the
same way. Also \(\|J_n(x,0)+z\|\le r^{-1/2}\|x+z\|\).
Convexity, lower semicontinuity and the lattice inequality give
\[
          \sqrt r\|u+z\|\le\|F_cu+z\|\le r^{-1/2}\|x+z\|,
\]
as required.

For a general \(x\) use \(A_i,B_i\) from Step~3. Replace \(P,N\)
by \(P_i,N_i\), \(R\) by \(I-2T^{-1}N_iT\) and each \(H\) by
\(H\cap A_i\). All words act on the same \(Y\oplus Y\).
Each coordinate converges in the pairings for a fixed word
by \eqref{product} and weak continuity of \(T,T^{-1}\).
Lower semicontinuity proves \eqref{comp} in full generality.

\Needspace{5\baselineskip}
\pdfbookmark[4]{Step 5. Passing from words to a commutator}{rectStep5}
\smallskip\noindent\emph{Step 5. Passing from words to a commutator.}
The partition and truncation limits are complete. We may now
let the word length depend on \(c\), since \eqref{comp} holds with
one constant for all finite words at each \(c\).
As \(c\downarrow0\), in operator norm,
\[
 W_c=
 \begin{pmatrix}R&0\\0&I\end{pmatrix}
 +\sqrt c\,\begin{pmatrix}0&(R-I)P\\P(R-I)&0\end{pmatrix}
 +O(c).
\]
Conjugation by \(\Delta\) reverses the off-diagonal terms.
Using \(W_c^{-1}=W_c\) and \(R=I-2Q\) we obtain
\begin{equation}\label{firstorder}
 \Delta W_c\Delta W_c^{-1}
     = I+\sqrt c\,L+O(c),\qquad
 L=\begin{pmatrix}0&a\\b&0\end{pmatrix},\quad
 a=4QP,\quad b=-4PQ .
\end{equation}
For \(t\in\R\), take integers \(m_c\) with \(m_c\sqrt c\to t\).
Writing \(D_c\) for the left side of \eqref{firstorder}, we have
\(\log D_c=\sqrt c\,L+O(c)\) by the norm convergent power series
near \(I\). Thus \(m_c\log D_c\to tL\), since \(|m_c|c\to0\),
and \(D_c^{m_c}\to\exp(tL)\) in operator norm. Negative powers
are words as well, since the letters are involutions. Conjugating by \(\Sigma_H\) gives
\(\exp(tL_H)\), where \(L_H=\Sigma_H L\Sigma_H\).
Approximate all factors of any fixed finite product of these
exponentials using the same \(c\). The approximating product
is a single word, so \eqref{comp} passes to the limit with
constant one. This use of the complete word is essential. A bound
on the first coordinate alone cannot be iterated through
intermediate pairs whose second coordinate may be nonzero.

In particular this bound holds for the first coordinate of
\(\exp(t[L,L_H])(x,0)\) for every real \(t\). Indeed,
\[
 e^{hL}e^{hL_H}e^{-hL}e^{-hL_H}=I+h^2[L,L_H]+O(h^3).
\]
For \(t>0\) take \(h=\sqrt{t/m}\) and the \(m\)-th power, then
let \(m\to\infty\). Interchange the two generators for \(t<0\).
Since \(L_H\) has off-diagonal blocks \(S_Ha,bS_H\),
\[
 [L,L_H]=\begin{pmatrix}abS_H-S_Hab&0\\0&0\end{pmatrix},
 \qquad ab=-16QPQ.
\]
Exponentiation now leaves the first copy invariant. The estimate
on that coordinate gives dissipativity for both signs of the
first block, which is continuous for the pair. As \(\HH=0\), it
vanishes. Consequently
\[
                       [QPQ,M_H]=0\qquad(H\subset A).
\]

\Needspace{9\baselineskip}
\pdfbookmark[4]{Step 6. Vanishing of the rectangle}{rectStep6}
\smallskip\noindent\emph{Step 6. Vanishing of the rectangle.}
Taking \(H=A\) shows that \(QPQ\) preserves \(PY\). Commutation
with every subcut makes its restriction multiplication by a
bounded function \(g\), as in the proof of Lemma~\ref{kernel}.
On \(E_j=\{s\in A:|g(s)|\ge1/j\}\), every \(y\) supported on
\(E_j\) equals \(QPQ(\id_{E_j}y/g)\), with the quotient set to
zero elsewhere. Thus \(Qy=y\). Testing on \(\id_{E_j\cap C}\)
for every cylinder \(C\) shows that the row of \(Q\) restricted to
\(E_j\) is the point mass at \(s\) for almost every \(s\in E_j\).
Its diagonal would be one there. Hence each \(E_j\) is null.
We obtain \(QPQP=0\), in particular \((PQP)^2=0\).
The bounded powers lemma gives \(QP=0\), so \(NTP=TQP=0\).
This proves the proposition on each localized rectangle and hence
on the original one by Step~1.
\end{proof}

\section{Matrices with finite rows and columns}\label{matrices}

Throughout this section we continue to assume \(\HH=0\) until
we obtain a contradiction in Proposition~\ref{nonzero}. We use
\(T\) for a local operator in \(\mathcal V\). When \(T\in G\) is
one of the original isometries, its entries on a band refer to
\(T_\mu\). We specify the measure whenever we compare bands.
\subsection{Finiteness and reciprocity}

\begin{lem}\label{finite}
Every \(T\in\mathcal V\) has finitely supported rows and columns
off null sets. Nonzero entries lie on a countable union of graphs of
partial Borel bijections preserving null sets in both directions.
In the notation \(T(t,s)=k_T(t,\{s\})\), every such entry satisfies
\(T(t,s)T^{-1}(s,t)>0\).
\end{lem}
\begin{proof}
\emph{Step 1. A countably additive mean of the diagonals.}
Let \(\delta_B\) be the diagonal of \(Q_B=T^{-1}M_B T\).
It is finitely additive modulo null sets, takes values in
\([0,1]\), and \(\delta_K=1\). The function
\(\nu(B)=\int\delta_B\,d\mu\) is Baire class one on the complete
measure algebra with symmetric difference metric. In fact
\[
 \nu(B)=\lim_n\int\sum_{C\in\mathcal P_n}\id_C Q_B\id_C\,d\mu .
\]
Each term is continuous in \(B\) by absolute continuity of the
integral in fixed pairings. The integrands converge pointwise almost
everywhere by the row formula. They are uniformly integrable for fixed
\(B\), since they are averages of \(S Q_B S1\) over cell signs \(S\).
Indeed the order interval of functions of modulus at most one is
compact for the pairing, by weak-star compactness in \(L_\infty\).
Its image under \(Q_B\) is weakly compact in \(L_1\), so the
Dunford--Pettis criterion gives uniform integrability. This property
is preserved by sign changes and convex combinations. As a Baire
class one function on a complete metric space, \(\nu\) has a
continuity point \(B_0\). At this point we obtain \(\nu(D)=\nu(B_0\cup D)-\nu(B_0\setminus D)\to0\)
as \(\mu(D)\to0\). Thus \(B\mapsto\delta_B\) is continuous into
\(L_1(\mu)\) since \(|\delta_B-\delta_C|\le\delta_{B\triangle C}\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. Probability measures representing the diagonals.}
We enforce finite additivity simultaneously on the countable
cylinder algebra and extend by Riesz representation. This gives probability rows \(p_s\), first
on Cantor space. Their evaluations on Borel sets are measurable by
the monotone class theorem. Recall the Borel embedding \(\iota\) fixed above. The finite additivity of \(\nu\) and its
continuity at the empty set for the measure metric imply countable
additivity. The mean of these probability rows agrees with
\(\iota_*\nu\) on cylinders, hence on all Borel sets. Thus almost
every row is concentrated on \(\iota(K)\). For a Borel set \(B\subset K\)
and dyadic \(D\), the two bounds
\[
 \|p_\cdot(B)-p_\cdot(D)\|_1\le \nu(B\triangle D),\qquad
 \|\delta_B-\delta_D\|_1\le \nu(B\triangle D)
\]
give \(p_s(B)=\delta_B(s)\) almost everywhere by approximation
in the measure metric. The exceptional set may depend on \(B\).
Lemma~\ref{angle} applied to \(I-2Q_B\) gives
\(p_s(B)\in\Lambda=\{(1-\cos(\pi r))/2:r\in\mathbb Q\}\)
almost everywhere.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Why the probability rows have finite support.}
Let \(J\) be the measurable set of \(s\) for which the number of
cells \(C\in\mathcal P_n\) with \(p_s(C)>0\) tends to infinity.
Suppose \(\mu(J)>0\). The sets
\[
     \{B:\mu\{s\in J:p_s(B)=v\}\ge1/l\},
                  \qquad v\in\Lambda,\quad l\ge1,
\]
cover the measure algebra and are closed by almost everywhere
subsequence convergence and reverse Fatou. Indeed, for any fixed
\(B\), countability of \(\Lambda\) forces at least one of these
levels to have positive measure in \(J\). The Baire category theorem
and density of dyadic sets give a ball of radius \(\gamma>0\)
about a dyadic \(B_0\) in one such closed set.
Flip membership of each cell at a finer level independently with fixed
probability \(0<c<\min(1/2,\gamma/2)\). Since
\(\mathbb E\mu(B\triangle B_0)=c\), Markov's inequality puts \(B\)
in the ball with probability at least \(1/2\). For the fixed
\(v,l\) defining the closed set, it follows that
\[
 \frac{1}{2l}\le\mathbb E\mu\{s\in J:p_s(B)=v\}
       =\int_J\mathbb P\{p_s(B)=v\}\,d\mu(s).
\]
For each \(s\in J\) the random mass is a constant plus a Bernoulli
sum with an increasing number of nonzero coefficients. Keep at least
half with the same strict sign and condition on the others.
The subsets yielding a prescribed value form an antichain.
Along the initial segments of a uniform random permutation at most
one subset belongs to the antichain, so the sum of its proportions
at each size is at most one. The probability of any value is therefore
at most \(\max_j\binom{k}{j}c^j(1-c)^{k-j}\to0\) by Stirling,
where \(k\) is the number retained. Dominated convergence on \(J\)
contradicts the lower bound. Thus almost every \(p_s\) has only
boundedly many positive cells as the level increases. These cell
counts are nondecreasing. Once they stabilize, each positive cell
has exactly one positive child of the same mass. Continuity from
above on each of these finitely many branches gives a point mass,
so \(p_s\) has finite support.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. From probability rows to operator rows.}
The probability rows just obtained describe the diagonal of a
conjugated cut. We now use Proposition~\ref{rect} to control the
support of the signed rows of \(T\) itself.
Let \(q_t\) denote the probabilities for \(T^{-1}\). Fix a cylinder
\(D\) and put \(E=\{t:q_t(D)=0\}\). Proposition~\ref{rect}
gives \(M_DT^{-1}M_E=0\), so \((TM_DT^{-1})M_E=0\).
By the bounded powers lemma the reverse product vanishes as well.
Hence \(M_E T M_D=0\). Testing on every subcylinder of \(D\) shows
that for almost every \(t\in E\) the restriction of \(k_T(t,\cdot)\)
to \(D\) vanishes. There are only countably many cylinders, and
those missing the finite support of \(q_t\) cover its complement.
Thus almost every row of \(T\) is supported by the finite support
of \(q_t\). Interchanging the two operators gives the same conclusion
for \(T^{-1}\).

The finite sums represent the action on every fixed \(y\in Y\).
Indeed, truncations converge in the pairings, so their images
are uniformly integrable in \(L_1(\mu)\), whereas the row sums
converge pointwise almost everywhere by the null-set property.
Composing on cylinders and identifying finite measures gives
\begin{equation}\label{reciprocal}
       q_t(D)=\sum_{s\in D} T(t,s)T^{-1}(s,t)
\end{equation}
for all Borel \(D\) off a single exceptional set of outputs.
In the composition, almost every row avoids the null set where
the inverse row formula fails on some cylinder. Since each nonzero
entry of the row lies in the finite support of \(q_t\), its product
in \eqref{reciprocal} is strictly positive.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 5. Reciprocal columns and partial bijections.}
Apply the same reasoning to \(T^{-1}\). Remove the exceptional
sets of rows on the two sides and iteratively their preimages
along all enumerated atom maps in both directions, as in
Step~2 of Proposition~\ref{rect}. This removes only null sets.
Every remaining column is contained in a finite reciprocal row.
Splitting the graph of the \(i\)-th atom of one row according to
the index \(j\) of the return atom of the reciprocal row gives
partial Borel bijections. Their inverses are the corresponding
restrictions of the \(j\)-th atom maps. Both maps preserve null
sets by Lemma~\ref{kernel}.
\end{proof}

\subsection{Graph classes and root components}
Fix the countable group of local words generated by the
\(\Gamma\)-action and the dyadic signs. Remove exceptional sets
for all row identities, products, inverses and diagonal bounds in
this group. Also remove all points linked to these sets by finite
paths in the partial bijections of Lemma~\ref{finite}. This
\emph{saturation} is null by countability and preservation of
null sets in both directions. The remaining points split into
countable \emph{graph classes} under these paths. On each class
the matrices act on the algebraic space of finitely supported
real lists. A second decomposition, into root components, will
be made within each class.

\smallskip\noindent\emph{Simulating coordinate signs.}
We adjoin the individual coordinate signs to this matrix group
to form \(\mathcal H\). This is an operation on lists in one
graph class. A singleton can be null for \(\mu\), so we justify
the use of these signs separately. On finitely many finitely supported vectors
any word in the enlarged group can be simulated by an old word.
Replace each added sign by a dyadic sign agreeing on the finite
supports present at that step. One can
simultaneously simulate an inverse word by imposing both lists of
requirements at each occurrence. Hence all diagonal entries are bounded
by one in modulus, and diagonal entries of conjugates of single
coordinate signs lie in \(\cos(\pi\mathbb Q)\). For the latter
claim simulate the conjugating word and its inverse and separate the
flipped index from the other indices present.

Given indices \(i,j\) in a class there exists \(H\in\mathcal H\)
with \(H(i,j)\ne0\). To combine two steps of a path through \(l\), use
\[
  (AB)(i,j)-(AS_{\{l\}}B)(i,j)=2A(i,l)B(l,j).
\]
If the right side is nonzero, at least one of the two group
elements on the left has the desired entry. Induction on the path
length gives the assertion.
Applying the diagonal bound to \(HV\) and \(HS_{\{j\}}V\)
shows \(|H(i,j)V(j,i)|\le1\) for every \(V\in\mathcal H\).
Thus each entry is bounded uniformly over the group, with a bound
depending on the entry.

\smallskip\noindent\emph{A Euclidean structure on each root component.}
Call the vectors \(u=V e_i\) roots and put
\(f_u(w)=(V^{-1}w)(i)\). The reflection \(R_u w=w-2f_u(w)u\)
belongs to \(\mathcal H\). On the span of any finite list of roots
the corresponding reflections generate a relatively compact group.
Indeed, the union of the supports is finite, and the entry bounds
hold for products and inverses alike. Average an inner product over
the compact closure of the group on this span. Each reflection is
orthogonal and \(f_u(w)=\langle w,u\rangle/\langle u,u\rangle\)
there. Including two presentations of \(u\) and an arbitrary
test coordinate in the same list shows that \(f_u\) is independent
of its presentation.

Join two roots \(u,v\) when \(f_u(v)\ne0\), equivalently when
\(f_v(u)\ne0\) by the preceding finite-dimensional argument.
Call the connected components \emph{root components}. The size
of a component will always mean the number of coordinate axes it
contains. On each edge
the ratio of the squared lengths is fixed by
\(\ell(u)^2 f_u(v)=\ell(v)^2 f_v(u)\). These ratios are consistent
around every cycle by the finite-list construction. Thus on each
connected component we have lengths up to common scale, defining a
Euclidean structure by making the coordinate axes orthogonal with
the prescribed lengths. Indeed all coordinates in the support of a
root lie in its component, and one can include these axes and any
finite connecting paths in the averaging argument. The group acts by
similarities between components, carrying roots and their functionals
along. For \(u=Ue_i,\ v=Ve_j,\ W=U^{-1}V\), the cosine \(q(u,v)\)
satisfies
\[
 q(u,v)^2=f_u(v)f_v(u)=W(i,j)W^{-1}(j,i).
\]
The \(i\)-th diagonal entry of \(WS_{\{j\}}W^{-1}\) is
\(1-2q(u,v)^2\), so \(q(u,v)\in\cos(\pi\mathbb Q)\).

\smallskip\noindent\emph{Finiteness on the span of a finite list.}
Any finite list generates a finite reflection group on its span.
Indeed the pairwise cosines of its unit normals generate a number
field. Images of the normals under the reflections are linear
combinations with coefficients in this field, and their inner
products with the normals are again cosines of rational multiples
of \(\pi\). Only finitely many such numbers lie in a fixed number
field \(F_0\). Indeed for \(q=\cos\alpha\in F_0\),
\(\alpha\in\pi\mathbb Q\), the root of unity \(\exp(i\alpha)\)
satisfies \(z^2-2qz+1=0\). Its degree over \(\mathbb Q\) is at most
\(2[F_0:\mathbb Q]\), whereas a primitive \(n\)-th root has degree
\(\varphi(n)\ge\sqrt{n/2}\). The inner products with the spanning
list determine each image, proving finiteness.

\Needspace{7\baselineskip}
\begin{aux}[Three-dimensional bound]
In an infinite root component, all cosines between roots belong to
\[
             \mathcal C=\{\cos(k\pi/m):1\le m\le5,\ 0\le k\le m\}.
\]
In the orthonormal coordinates \(d_i=e_i/\ell(e_i)\) each normalized
root is supported on at most ten coordinates.
\end{aux}
\begin{proof}
It suffices to consider two independent nonorthogonal roots.
On a path from the pair to a root outside their plane, the first
root outside the plane is nonorthogonal to at least one member
of the pair. The resulting triple spans a three-dimensional space
and generates a finite irreducible reflection group there. Indeed
in an invariant orthogonal decomposition the negative eigenline
of each reflection must lie in one summand. Connectivity forces
all three lines into the same summand.

Let \(H\) be its determinant-one subgroup. It contains a nontrivial
rotation. On the unit sphere consider the poles of all nonidentity
rotations in \(H\). If \(m_i\) are the stabilizer orders for the
distinct orbits of poles, counting incidences of rotations and poles
gives
\[
       2(|H|-1)=\sum_i\frac{|H|}{m_i}(m_i-1).
\]
As \(m_i\ge2\), there are two or three orbits. With two, both
orders equal \(|H|\), so the common axis is invariant under the full
group by normality. With three, if the largest order \(m\) is at
least six, the other two must be two, since
\(\sum_i1/m_i>1\). Then \(|H|=2m\). The two poles of order \(m\)
are antipodal and form an invariant pair under the full group.
Both cases contradict irreducibility. Thus each rotation has order
at most five, since it fixes a pole. The product of the original
two reflections rotates through twice the angle between their
normals up to orientation, which proves the cosine bound.

Each coefficient of a normalized root is its cosine with a coordinate
axis. A nonzero coefficient has absolute value at least
\(\cos(2\pi/5)\). Since \(11\cos^2(2\pi/5)>1\), the sum of squares
gives the stated bound.
\end{proof}

\subsection{Distinguished lines}

\begin{lem}\label{canonical}
In every component with infinitely many axes there is a distinguished
orthogonal system of lines partitioning the coordinates into singleton
blocks and pairs. A singleton gives its axis, and a pair \(i,j\)
gives the two diagonals of \(d_i,d_j\). The matrices permute the
lines, and the blocks and lines persist under enlargements retaining
the old roots and their functionals extended by zero.
\end{lem}
\begin{proof}
\emph{Step 1. Finding a common part through each coordinate.}
Take all lines through nonzero \(u\) for which there are normalized
roots \(u+v_n\) with \(v_n\ne0\) and the supports of \(u,v_1,v_2,\ldots\)
pairwise disjoint. Each index \(i\) occurs in such a common part.
Indeed for every other axis \(j\) in the component a root meets both indices.
Take a shortest path of nonorthogonality between their axes.
Write this path as \(e_i,r_1,\ldots,r_m,e_j\).
Nonconsecutive roots are orthogonal by minimality. Start with
\(w=r_1\) and reflect successively in \(r_2,\ldots,r_m\).
Before the step at \(r_k\), the current \(w\) pairs nontrivially
with \(r_k\) and is orthogonal to \(r_{k+1}\), where
\(r_{m+1}=e_j\). Consequently
\[
 \langle R_{r_k}w,r_{k+1}\rangle
      =-2f_{r_k}(w)\langle r_k,r_{k+1}\rangle\ne0 .
\]
The \(i\)-th coordinate is preserved since \(r_k\perp e_i\)
for \(k\ge2\). This gives the desired root, including the case
\(m=1\) where no reflection is needed.

From infinitely many distinct supports meeting \(i\), keep fixing
one more index occurring infinitely often and passing to that
subfamily. The uniform size bound stops this procedure. The remaining
nonempty parts admit a disjoint subsequence by finite avoidance,
and the common coefficients may be fixed since their list is finite.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. The shape of the common part.}
Write \(a=\langle u,u\rangle\in(0,1)\). Reflect the first root in
the subsequent ones in turn. After \(k\) steps its projection onto
the common support is \((1-2a)^k u\). Indeed the next remainder
is orthogonal to all preceding supports, so the next reflection
multiplies this projection by \(1-2a\). Since \(|1-2a|<1\), a
nonzero value of \(1-2a\) would give infinitely many distinct
coefficients at any index in the common support. Thus \(a=1/2\). The only nonzero squares in the list at most
\(1/2\) are \(1/2,1/4,(3-\sqrt5)/8\). Irrationality excludes the
last in a sum equal to \(1/2\). Thus \(\sqrt2 u\) is a signed axis
or a unit diagonal. For two common parts choose remaining supports
avoiding each other and both common supports. Their inner product
is a cosine in \(\mathcal C\). Distinct nonorthogonal lines would
give modulus \(1/4\) or \(1/(2\sqrt2)\), both impossible.
A coordinate sign supplies the other diagonal of each pair.
This proves the partition.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Invariance and persistence.}
Applying a matrix and dividing by its similarity factor preserves
the defining property after passage to a subsequence. Indeed every coordinate
occurs in only finitely many images of the disjoint parts by row
finiteness. Use the inverse for surjectivity. Upon enlargement each
old witnessing sequence persists up to a common rescaling. Orthogonality
and the presence of both diagonals force the old blocks to persist.
\end{proof}

\subsection{Enlarging the band}
The objects needed below can be tested in a countable enumeration
of the class of a given point by finite paths in the graphs of
Lemma~\ref{finite}. Repetitions are allowed. Roots are obtained by words
with a finite list of coordinate signs. Connectivity is witnessed
by finite paths, along which length ratios are computed with the
initial axis given length one. No simultaneous choice of scales
on all components is needed. For a given initial index \(i\), the candidates through \(i\) in
Lemma~\ref{canonical} are, up to sign, \(d_i/\sqrt2\) and
\((d_i\pm d_j)/2\), with \(j\) in the same root component.
This is a countable list. To test a candidate, require that
for every finite list of indices a normalized root has this common part and a nonempty remainder avoiding the list
and the common support. Successive finite avoidance gives the required
infinite sequence. In particular, the partner of a paired index
and the ratio of their lengths are measurable.

Under enlargement identify the old band with the support of the
old measure relative to the new one. The old group elements act
block diagonally for this cut by Lemma~\ref{normal}. Testing rows on the
countable cylinder algebra shows that their old rows agree and
that the cross terms vanish, after discarding null sets and
their saturations under finite graph paths. The same holds for
the inverse matrices. Old roots and their functionals therefore
persist by extension by zero, so Lemma~\ref{canonical} applies.

\smallskip\noindent\emph{Excluding finite root components.}
We now choose the initial subgroup so that every further
enlargement retains a witness against each finite component.
Choose pairwise disjoint nonempty open sets \(O_j\subset K\),
\(j\ge1\), and continuous nonzero functions \(\varphi_j\) supported in
\(O_j\). Such sets exist by taking distinct points converging to a
limit in the infinite compact metric space \(K\), with distances to
the limit decreasing by a factor of at least four, and taking balls
of radii one quarter of those distances.
By transitivity choose \(S_j\in G\) with \(S_j\varphi_j=\|\varphi_j\|_X e\).
From now on consider norming bands for countable subgroups
containing all \(S_j\). Such choices exist by Lemma~\ref{normal} and the
condition is preserved under enlargement. Discard the exceptional
sets for these countably many identities and their row formulas,
together with their saturations under all finite graph paths.
The discarded set is null by the two-sided null-set property of
the partial bijections in Lemma~\ref{finite}.

Suppose a root component in the remaining set has a finite set
\(C\) of coordinate indices. Choose \(j\) with \(C\cap O_j=\varnothing\).
The matrix of \(S_j\) takes this component onto a component
with index set \(C'\). Every row indexed by \(C'\) is supported on
\(C\), since the matrix permutes components and the other components
have disjoint images. Thus \(S_j\varphi_j\) vanishes on \(C'\), whereas
it equals the nonzero constant \(\|\varphi_j\|_X\) there. This contradiction
shows that almost every index belongs to an infinite component.

\Needspace{7\baselineskip}
\begin{prop}\label{nonzero}
The Lie algebra \(\HH\) is nonzero.
\end{prop}
\begin{proof}
Assume still that \(\HH=0\). We will construct nonzero
\(w,w'\in X\) and a unit vector \(x_0\) such that every \(U\in G\)
sending \(w/\|w\|_X\) to \(x_0\) would annihilate \(w'\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 1. Atomlessness.}
For \(x\in S_X\), uniqueness of the norming functional gives
\(T^*j(x)=j(T^{-1}x)\). By transitivity the orbit of \(j(x)\)
is therefore the set of norm-attaining unit functionals. It is
dense by Bishop--Phelps~\cite{BP}. Every orbit in the dual sphere
is then dense, since the action is isometric.
An atom would give an isometric reflection with one-dimensional
negative eigenspace, making \(Z\) Hilbert by \cite{SZ}.
Indeed, writing the reflection as \(I-2a\otimes f\) with \(a,f\)
unit and \(f(a)=1\), conjugate by isometries taking \(a\) arbitrarily
near a prescribed unit \(b\). A weak-star subnet of the transported
functionals converges to \(g\) with \(g(b)=1\), giving the isometric
reflection \(I-2b\otimes g\) by pointwise convergence. On every
two-dimensional subspace these reflections restrict to
isometries whenever \(b\) lies in that subspace. Averaging gives
a single inner product for which all of them are orthogonal.
Every line occurs as a negative eigenline, so the norm is invariant
under every orthogonal reflection of the plane. It is therefore
Euclidean up to scale. The parallelogram identity follows on \(Z\). It holds also on
\(X\), which embeds isometrically into the Hilbert space \(Z^*\).
We have
\(Z_n^\sim=Z^*\) by reflexivity and \(X\subset Z_n^\sim\).
Plane rotations contradict \(\HH=0\). In particular no positive measure in \(Z\)
charges a point.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. The maximum row degree.}
In infinite components every row has between one and four entries.
If it has at least two, all rows of its output block have identical
input support. Indeed a singleton receives one distinguished line.
For an output pair, if the two incoming lines are diagonals of the
same pair, a signed permutation of normalized diagonals gives a
signed permutation of axes up to the common similarity factor.
Otherwise the incoming supports are disjoint and both rows see
their union. This proves both assertions.

Over all the bands and subgroups specified above, let \(d\) be the
largest row degree attained on a set of positive measure by some
member of one of these subgroups on its band. The preceding bounds
give \(1\le d\le4\). If \(d=1\), almost every row of \(S_1^{-1}\)
has exactly one nonzero entry. Hence \(S_1^{-1}e\) is nonzero almost
everywhere. Yet it equals \(\varphi_1/\|\varphi_1\|_X\), which vanishes on \(O_2\).
The band measure gives \(O_2\) positive mass, since it norms \(X\)
and \(\varphi_2\ne0\). Thus \(d\ge2\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Two vectors on disjoint blocks.}
Choose a band with measure \(\mu_0\) and an isometry \(T\) realizing
this maximum. On the set of rows of degree \(d\), normalize the
restriction of \(\mu_0\) to a probability and map a row to the list
of its input indices in a fixed Borel order. The resulting distribution
on \(K^d\) has no point masses. Indeed the rows using any one fixed
index form a null set by the row null-set property and atomlessness.
The distribution is concentrated on its topological support and on
lists of distinct entries. We can thus choose two such lists in the
support with different underlying sets. Choose disjoint open
neighbourhoods of the distinct points in their union, using the same
neighbourhood for a common point. Write \(U_i,V_i\) for the two
lists of neighbourhoods. There are at least \(d+1\) distinct ones.
Take continuous nonnegative \(h_i,k_i\) supported in \(U_i,V_i\)
and positive around the selected points. Then
\[
            w=\bigwedge_{i=1}^d|T h_i|,\qquad
            w'=\bigwedge_{i=1}^d|T k_i|
\]
are nonzero. On a positive-measure set of rows near the first
list, each \(h_i\) has precisely one contributing input, and
similarly for \(k_i\) near the second list.

On any enlargement, \(w\) and \(w'\) have disjoint block supports
off a null set. Indeed, \(w(t)>0\) forces the row to meet each
\(U_i\), hence to have exactly \(d\) entries by the global
maximality of \(d\). Since \(d\ge2\), every row of its output
block has the same input support. These \(d\) points cannot meet
all the \(U_i,V_i\), so \(w'\) vanishes on that block. Here and
below we saturate the exceptional sets in each fixed enlargement.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. Choosing the target before the isometry.}
Almost every index for \(\mu_0\) already belongs to an infinite
root component. We choose a strictly positive continuous \(x\)
whose coefficients on all distinguished lines of the block of
\(\mu_0\)-almost every index are nonzero. Take a separating
sequence \(g_n\) of
continuous functions bounded by one and put
\[
           x(t)=\exp\Big(\sum_{n\ge1}2^{-n}\eta_n g_n(t)\Big),
\]
where the \(\eta_n\) are independent uniform variables on \([0,1]\).
The series converges uniformly. For a paired block \(i,j\)
the two coefficients are
\((\ell(e_i)x(i)\pm\ell(e_j)x(j))/\sqrt2\). The sum is positive,
and equality of the two terms has probability zero by conditioning
on all but one variable whose function separates \(i,j\). The event
is jointly measurable in the random coefficients and the initial
index by the measurable partner and length ratio constructed above.
Fubini's theorem therefore gives the required choice of \(x\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 5. Transporting the two vectors.}
Set \(x_0=x/\|x\|_X\). We now choose \(U\in G\) with
\(Uw=\|w\|_X x_0\) and
enlarge the group and the band to include \(U\). Remove the
saturated exceptional sets also for the row formulas on \(w,w'\)
and the identity for \(Uw\). The old blocks persist. The exceptional sets removed in this
enlargement are also \(\mu_0\)-null by absolute continuity.
We use the nonvanishing of the target coefficients only on the
old band. At almost every initial index each output line of its block receives a nonzero
coefficient of \(w\) from an input line. This assertion applies
to function values because each output uses finitely many inputs.
On every corresponding input block \(w'\) is zero, by disjointness
of block supports on the enlarged band. Thus \(Uw'=0\) almost
everywhere for \(\mu_0\), since \(\mu_0\) is absolutely continuous
with respect to the new measure. The initial band norms \(X\),
so \(Uw'=0\) in \(X\), a contradiction.
\end{proof}

\section{Cuts commuting with all infinitesimal rotations}\label{cuts}

We now use \(\HH\ne0\), proved in Proposition~\ref{nonzero}.
The closed linear span of the ranges \(LZ\), \(L\in\HH\), is
nonzero. Since the adjoints of \(G\) normalize \(\HH\), this
span contains the adjoint orbit of one of its unit vectors.
That orbit is dense in the unit sphere of \(Z\), as in Step~1
of Proposition~\ref{nonzero}. Thus the span is all of \(Z\).
Let \(\A\) consist of all band projections on \(Z\) commuting with
\(\HH\). The dual lattice is Dedekind complete. The family \(\A\)
is closed under complements and arbitrary suprema by passage from
finite suprema to increasing nets in the order continuous pairing.
We use repeatedly that a continuous operator for this pairing
annihilating all cuts of a vector annihilates its principal band.
Indeed one first approximates bounded densities by simple functions
and then truncates arbitrary densities.

\Needspace{7\baselineskip}
\begin{lem}\label{commutant}
An isometric involution \(R\) on \(Z\), continuous in the pairing
and commuting with \(\HH\), is a band sign. Consequently \(T^*\)
normalizes \(\A\) for every \(T\in G\), and
\begin{equation}\label{separate}
    P\in\A,\quad P\ne0,\quad x\in X,\quad x|_{PZ}=0
                              \quad\Longrightarrow\quad x=0.
\end{equation}
\end{lem}
\begin{proof}
\emph{Step 1. Isolating the off-diagonal part of \(R\).}
We must show that \(R\) commutes with each cut \(C\).
Put \(D=I-C\), \(S=D-C\) and
\[
 K_0=(R-SRS)/2=CRD+DRC.
\]
It suffices to prove \(K_0=0\). Since \(S\HH S=\HH\), both \(SRS\)
and \(K_0\) commute with \(\HH\).
For disjoint cuts \(A,B\) and \(L\in\HH\), write
\(S_{\epsilon,\eta}=\epsilon A+\eta B+(I-A-B)\) with independent
symmetric signs \(\epsilon,\eta\). Extracting the mixed term gives
\[
 H_{A,B}=ALB+BLA
   =\mathbb E(\epsilon\eta S_{\epsilon,\eta}LS_{\epsilon,\eta})\in\HH .
\]
If \(A,B\le C\), the two equal products \(K_0H_{A,B}\)
and \(H_{A,B}K_0\) have disjoint ranges and vanish, and similarly
inside \(D\). If \(A\le C,\ B\le D\) write \(H=H_{A,B}\).
Now \(K_0 H\) preserves both cuts. For disjoint cuts \(U,V\le C\),
\[
 UK_0HV=UK_0BLAV=UK_0H_{AV,B}V=UH_{AV,B}K_0V=0 .
\]
The same holds in \(D\), so \(K_0H\) commutes with every cut.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. The spectral restriction.}
We show that \(K_0H=0\). In the complexification
\[
 4K_0^2=2I-(RS)^2-(RS)^{-2},\qquad
 \sigma(K_0^2)\subset[0,1],\qquad \sigma(H)\subset i\R .
\]
Indeed \(RS\) has bounded powers in both directions and \(H\)
has bounded real exponentials. The spectral mapping theorem
gives the two inclusions. To combine them, choose a maximal
commutative unital subalgebra containing \(K_0,H\). It is inverse
closed, since the inverse of any invertible member commutes with
the whole subalgebra. For each character \(\chi\) we have
\(\chi(K_0^2)\in[0,1]\) and \(\chi(H)^2\le0\). Their products
give \(\sigma((K_0H)^2)\subset(-\infty,0]\).

A real operator \(J\) commuting with every cut satisfies
\(|Ju|\le\|J\|u\) for positive \(u\). Otherwise cut on the band
of \((|Ju|-a u)^+\) for a suitable \(a>\|J\|\). For that cut
\(E\), \(Eu\ne0\) since \(EJu=JEu\ne0\). Thus
\(|JEu|\ge a Eu\), contrary to the norm bound.
On the principal ideal of \(u\) it therefore acts by the bounded
density \(Ju/u\), by approximation with simple multiples. Every
essential value of that density lies in the spectrum by testing on
the cuts where the density is within \(\eps\) of that value.
Consequently \(\sigma(J^2)\subset(-\infty,0]\) forces \(J=0\).
This proves \(K_0H=0\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Vanishing on all of \(Z\).}
Split arbitrary disjoint \(A,B\) by \(C,D\) and sum the four
identities to obtain \(K_0H_{A,B}=0\). Multiplying on the right
by \(B\) gives \(K_0ALB=0\). Let \(E\) be the largest band projection with
\(K_0E=0\), obtained by increasing finite joins using continuity
in the pairing. Replacing \(A\) by any subcut shows that \(K_0\)
annihilates all cuts of \(ALBf\), hence its principal band.
For \(F=I-E\) we conclude \(FALB=0\) whenever \(AB=0\).
Taking \(B=I-A\) and interchanging \(A,B\) shows that both
off-diagonal blocks of \(FL\) vanish. Thus \(FL\) commutes with
every cut. In particular \(FL=FLF\)
and \(FL^k=(FL)^k\) for \(k\ge1\), by induction. It follows that
\(F\exp(tL)|_{FZ}=\exp(tFL|_{FZ})\) is contractive for both signs
of time. The restriction of \(FL\) to \(FZ\) is a real multiplier
whose spectrum is purely imaginary. The same spectral argument gives
\(FL=0\). Density of the ranges forces \(F=0\), so \(K_0=0\).
As \(C\) was arbitrary, \(R\) is a multiplier on each principal
band, taking values in \(\{-1,1\}\) since \(R^2=I\).
The corresponding positive and negative cuts agree on overlaps
and their suprema give a band sign.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. Normalization and separation.}
Conjugate \(I-2P\), \(P\in\A\), by \(T^*\). The result satisfies
the same commutation hypothesis and hence is a band sign, proving
normalization. If a nonzero \(x\in X\) vanished on a nonzero
\(\A\)-band, transport it to a multiple of \(e\). Indeed if \(Tx=\|x\|e\) and \(x\) annihilates \(PZ\),
then \(e\) annihilates \((T^*)^{-1}PZ\). This is a nonzero
\(\A\)-band and contains a nonzero positive measure, on which
\(e=1\) has positive integral. This proves \eqref{separate}.
\end{proof}

\Needspace{7\baselineskip}
\begin{lem}\label{propagate}
If \(B,C\) are disjoint cuts with \(CLB=0\) for all \(L\in\HH\),
the smallest member of \(\A\) dominating \(B\) is disjoint from \(C\).
\end{lem}
\begin{proof}
Adjoin to \(B\) the bands generated by all \((I-B)LBf\) and take
their join \(P\) with \(B\). This misses \(C\). Set \(D=P-B\),
\(F=I-P\), so \(FLB=0\). For \(A\le D\), the bracket of
\(FLA+ALF\) and \(AHB+BHA\) is in \(\HH\) for \(L,H\in\HH\).
Multiplying by \(F\) on the left and \(B\) on the right gives
\(FLAHB=0\). Thus \(FL\) annihilates all cuts of \(DHBf\), hence
their bands, and therefore \(D\) by continuity in the pairing.
It follows that \(FLP=0\). The exponentials of \(L\) preserve
\(PZ\) onto itself. The period argument of Lemma~\ref{normal}
makes them commute with \(P\). Differentiation gives \(P\in\A\).
Since \(B\le P\) and \(PC=0\), the least member of \(\A\)
dominating \(B\) is disjoint from \(C\).
\end{proof}

\subsection{Norming pairs and their bands}
A norming pair \(x,f\) in \(Z_n^\sim,Z\), meaning that
\(\langle x,f\rangle=\|x\|\|f\|\), satisfies
\begin{equation}\label{off}
 \langle a x,L(b f)\rangle=-\langle b x,L(a f)\rangle
                  \qquad(L\in\HH)
\end{equation}
for bounded multipliers \(a,b\) supported on disjoint bands.
Indeed \(\langle S x,L(S f)\rangle=0\) for each band sign \(S\)
by differentiating at a norming pair. Extract the mixed coefficient
for two cuts, then use linearity and uniform approximation.
If \(u\in X\) and \(u\ge\delta e\) for some \(\delta>0\), put
\(m=j(u)\ge0\). The band \(P\) generated by \(m\) belongs to
\(\A\). In \eqref{off} use \((u,m)\), \(a\) on \(I-P\),
\(b\) on \(P\). Testing all subcuts and using the lower bound on
\(u\) gives \((I-P)L(bm)=0\). Truncating densities then gives
\((I-P)LP=0\). Apply Lemma~\ref{propagate}. Moreover \(m\)
is strictly positive on \(X\), since a positive \(x\) with
\(m(x)=0\) annihilates \(PZ\) and \eqref{separate} applies.

\section{A real operator algebra of conjugated multipliers}\label{densities}
\subsection{Comparison of the two actions}

We next show why a Hilbert space appears. On the band of
\(m=j(u)\), division by \(u\) gives a measure \(\nu\) for which
\(u\nu=m\). We will show that the same identification of functions
with measures intertwines the two actions of every conjugated sign.
The point is to find one measure that works for all these signs
at a fixed \(u\).

Keep \(u,m,P\) as above and write
\(d\nu=dm/u,\ d\lambda=u\,dm\). These finite measures are
equivalent. The cuts of \(\A\) below \(P\) define a complete
sub-\(\sigma\)-algebra \(\mathcal F\) modulo null sets. Let
\(E_\lambda\) denote conditional expectation onto \(\mathcal F\)
for \(\lambda/\lambda(K)\). For each
nonempty open set \(O\subset K\),
\begin{equation}\label{full}
                  E_\lambda\id_O>0\quad\text{a.e.}
\end{equation}
If \(D=\{E_\lambda\id_O=0\}\) had positive measure, then
\(\lambda(D\cap O)=0\). A nonzero continuous function supported
in \(O\) would annihilate the nonzero \(\A\)-band corresponding to
\(D\), contrary to \eqref{separate}. On \(P\) we use the associate
description from Section~\ref{bands}. Normalizing \(m\) does not
affect the pairing with measures.

\Needspace{7\baselineskip}
\begin{lem}\label{ratio}
Let \(T\) be a surjective linear isometry of \(X\) and \(s\) a
Borel sign. Write \(R=(T^{-1})^*M_s T^*\) on \(Z\), and let \(R'\)
be its transpose in the pairing. On the band \(P\),
\[
                  R(v\nu)=(R'v)\nu
\]
whenever \(v\) belongs to the associate and \(v\nu\in PZ\).
\end{lem}
\begin{proof}
\emph{Step 1. Equality of supports.}
For every \(D\in\A\), \(T^*D(T^*)^{-1}\in\A\) by
Lemma~\ref{commutant}. This cut commutes with \(M_s\), so \(D\)
commutes with \(R\). In particular \(R\) preserves \(PZ\).
For a Borel sign \(t\) put \(y_t=R'(tu)\), \(g_t=R(tm)\), taking
restrictions to \(P\) after applying the global operators.
Since \(R^2=I\), the transformed global pair is norming.
Changing signs on the measure alone shows \(y_t\,dg_t/dm\ge0\).
We use the global pair in \eqref{off}, with multipliers supported
in \(P\), so the calculation only involves the displayed restrictions.
For \(D\in\mathcal F\), \(R M_D R=M_D\) on \(PZ\).
Consequently for any two signs \(t,r\),
\begin{equation}\label{pairs}
             \int_D y_t\,dg_r=\int_D tr\,d\lambda
                            =\int_D y_r\,dg_t .
\end{equation}
Thus every nonnull \(\mathcal F\)-set has positive mass for
\(y_t g_t\). Write \(U_y=\{y_t\ne0\}\), \(U_g=\{dg_t/dm\ne0\}\).
First take \(B=U_g\setminus U_y\) and \(C=U_y\), identifying sets
with their cuts on the band. In \eqref{off}, use the global pair
above with \(a\) supported on \(C\) and \(b\) on \(B\).
Then \(b y_t=0\). Varying \(a\) shows \(CL(bg_t)=0\), since
\(y_t\ne0\) on \(C\). Truncating densities relative to \(Bg_t\)
gives \(CLB=0\) for all \(L\in\HH\). By Lemma~\ref{propagate},
\(B\) lies in an \(\mathcal F\)-set disjoint from \(U_y\).
By \eqref{pairs} that set is null.

For the other inclusion use \(B=U_g\) and \(C=U_y\setminus U_g\).
Now \(ag_t=0\), so the same argument gives \(CLB=0\).
By \eqref{pairs} the least \(\mathcal F\)-set containing \(B\)
is the whole band modulo null sets. Lemma~\ref{propagate} forces
\(C\) to be null as well.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. A measurable density ratio.}
On the common support \(U\) put \(p=y_t/u,\ d=dg_t/dm,\ k=d/p>0\).
For \(0<a<b\) take the cuts \(B,C\) in \(U\) given by \(k\le a\)
and \(k>b\), respectively. Restrict both to where \(|p|,|d|\)
and their reciprocals are at most \(n\). For bounded functions
\(\alpha,\beta\) on these restricted cuts, in the order \(C,B\),
\eqref{off} applied first to \(y_t,g_t\) with multipliers
\(\alpha/p,\beta/p\), then to \(u,m\), gives
\[
 \langle\alpha u,L(k\beta m)\rangle
 =-\langle\beta u,L(k\alpha m)\rangle
 =\langle k\alpha u,L(\beta m)\rangle .
\]
Replace \(\alpha\) by \(k^{-1}\alpha\) and iterate. All the
multipliers are bounded on the restricted cuts at each fixed step.
We obtain
\[
 \langle\alpha u,L(\beta m)\rangle
 =\langle k^{-j}\alpha u,L(k^j\beta m)\rangle,\qquad j\ge1.
\]
The absolute value is at most
\(\|u\|\|L\|\|\alpha\|_\infty\|\beta\|_\infty(a/b)^j\).
Varying \(\alpha\) and truncating the input density as above gives
\(CLB=0\) on the restricted cuts. For two distinct truncation
levels use the identity for their maximum and compress on both
sides. Passing to increasing limits separately is legitimate
by continuity for the pairing.

Let \(b\downarrow a\). By Lemma~\ref{propagate}, the least
\(\mathcal F\)-set \(D_a\) containing \(U\cap\{k\le a\}\)
meets \(U\) precisely in this sublevel set modulo null sets.
For rational \(a>0\) choose increasing representatives, changing
only a null set. The complement of their union and their
intersection both miss \(U\) modulo null sets, so both are null
by \eqref{pairs}. The infimum of the rational levels containing
a point defines an \(\mathcal F\)-measurable \(q_t\), positive
and finite almost everywhere, which equals \(k\) on \(U\).
We have proved
\begin{equation}\label{factor}
                        dg_t=q_t y_t\,d\nu .
\end{equation}

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 3. Independence of the input sign.}
By \eqref{pairs} and \eqref{factor}, the measures
\(q_t y_t y_r\,d\nu\) and \(q_r y_t y_r\,d\nu\) have the same
restriction to \(\mathcal F\), with density \(E_\lambda(tr)\)
relative to \(\lambda\). On the \(\mathcal F\)-sets where both
factors and their inverses are bounded by \(n\), the first measure
is the second multiplied by the bounded \(\mathcal F\)-measurable
ratio \(q_t/q_r\). Restriction therefore gives
\[
             (q_t/q_r-1)\,E_\lambda(tr)=0 .
\]
Exhausting the band shows that \(q_t=q_r\) almost everywhere
on \(\{E_\lambda(tr)\ne0\}\).

In particular \(q_t=q_1\) where \(E_\lambda t\ne0\).
To treat \(\{E_\lambda t=0\}\), fix three pairwise disjoint
nonempty open subsets \(O_i\) of \(K\). By \eqref{full} their conditional
masses are positive almost everywhere and sum to at most one.
At least one mass is at most \(1/3\). Thus almost every point
of \(\{E_\lambda t=0\}\) lies in one of the six regions where
\(0<E_\lambda\id_H<1/2\), with \(H=O_i\cap\{t=\sigma\}\) and
\(\sigma\in\{-1,1\}\). For the corresponding \(r=1-2\id_H\),
\[
         E_\lambda r=1-2E_\lambda\id_H>0,\qquad
         E_\lambda(tr)=-2\sigma E_\lambda\id_H\ne0
\]
on that region. Consequently \(q_t=q_r=q_1\) there.
Write \(q=q_1\). The identity \(q_t=q\) holds for each fixed
\(t\), with an exceptional set that may depend on \(t\).

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 4. Elimination of the factor.}
Let \(D_n=\{1/n\le q\le n\}\). Uniform approximation by finite
linear combinations of signs gives, for bounded \(h\),
\begin{equation}\label{ratioext}
                     R(hm)=qR'(hu)\nu .
\end{equation}
Indeed on \(D_n\) one may test against indicators, since
\(\nu\le\delta^{-1}m\) and convergence in the associate implies
convergence in \(L_1(m)\). For general measurable \(h\) with
\(hm\in PZ\) and \(hu\) in the associate, truncate \(h\).
The two inputs converge in their respective weak pairings by
dominated convergence. For each Borel \(E\), test the two sides
on \(E\cap D_n\), using \(\id_{E\cap D_n}q\nu\in PZ\) on the right.
Continuity of \(R,R'\) for the pair gives \eqref{ratioext}.

Take \(h=\id_{D_n}q y_1/u\). By \eqref{factor},
\(hm=\id_{D_n}g_1\) and \(hu=\id_{D_n}q y_1\).
Both involutions commute with bounded \(\mathcal F\)-multipliers.
Since \(Rg_1=m\) and \(R'y_1=u\) on the band, \eqref{ratioext} gives
\[
               \id_{D_n}m=\id_{D_n}q^2u\nu=\id_{D_n}q^2m .
\]
Hence \(q=1\) almost everywhere. Taking \(h=v/u\) in
\eqref{ratioext} proves the lemma.
\end{proof}

\Needspace{13\baselineskip}
\subsection{The algebra and its operator norm}
\begin{prop}\label{algebra}
Let \(\D\) be the real unital algebra generated on \(X\) by
\[
        T M_a T^{-1},\qquad a\in C(K,\R),\quad T\in G ,
\]
where \(G\) is the group in Theorem~A.
Its operator norm closure is a real \(C^*\)-algebra with these
generators self-adjoint. For each \(u\ge\delta e\), \(\delta>0\),
it has a faithful isometric representation on \(L_2(\nu_u;\R)\),
\(d\nu_u=dj(u)/u\), agreeing on continuous inputs with its action
on \(X\). Moreover \(\D x\) is dense in \(X\) whenever \(x\ne0\).
\end{prop}
\begin{proof}
\emph{The common domain.}
We first prove the density assertion. Given \(x\ne0\), take
\(S\in G\) with \(Sx=\|x\|e\). Since \(S\D S^{-1}=\D\), we have
\(S\D x=\|x\|\D e\), a dense subspace because
\(C(K,\R)\subset\D e\). We now fix \(u\) and put \(\nu=\nu_u\), \(m=j(u)\). Write \(Y_P\) for the associate
on the band of \(m\) and set
\[
       \mathcal C_u=\{v\in Y_P:v\nu\in PZ\}.
\]
If \(|v|\le M u\), then \(v\in Y_P\) and \(|v|\nu\le M m\).
In particular all bounded functions belong to \(\mathcal C_u\), and
\[
       \int |v|^2\,d\nu\le\|v\|_{Y_P}\|v\nu\|_Z
                           \qquad(v\in\mathcal C_u).
\]
Thus \(\mathcal C_u\) is dense in \(L_2(\nu)\). We make no
assumption about inclusion of all of \(X\) in \(L_2(\nu)\).
Lemma~\ref{ratio} gives \((R'v)\nu=R(v\nu)\in PZ\) for
\(v\in\mathcal C_u\). It follows that \(R'\) leaves
\(\mathcal C_u\) invariant and
\[
             \int (R'v)w\,d\nu=\int v(R'w)\,d\nu
\]
for \(v,w\in\mathcal C_u\). Taking \(w=R'v\) and using
\((R')^2=I\) proves that \(R'\) extends to a self-adjoint
isometry on \(L_2(\nu)\).

The same intertwining formula holds by linearity for a simple
real multiplier \(a\) in place of the sign \(s\). If \(|a|\le1\),
it is a convex combination of signs on the finite partition of its
values. The resulting Hilbert space operator therefore has norm
at most one. Scaling and applying this bound to differences gives
operator norm convergence on \(L_2(\nu)\) under uniform approximation
of a bounded real multiplier \(a\). The corresponding conjugates on
\(Z\) and their transposes on \(Y_P\) also converge in operator norm.
For each \(v\in\mathcal C_u\), the limits in \(Y_P\) and in
\(L_2(\nu)\) agree in \(L_1(\nu)\). Testing on indicators passes
the intertwining identity to the limit. Hence the transpose of
\((T^{-1})^*M_a T^*\) preserves \(\mathcal C_u\) and acts there
by a self-adjoint operator on \(L_2(\nu)\) of norm at most
\(\|a\|_\infty\).

\smallskip\noindent\emph{Compatibility and faithfulness.}
For \(a\in C(K,\R)\) and \(x\in X\), the transpose in the
associate acts on the restriction of \(x\) as \(TM_aT^{-1}\),
as is seen by testing on measures of the band. If \(x\) restricts
to a member of \(\mathcal C_u\), so does the output of this
generator. Induction on the length of a product and linearity
therefore give compatibility for every polynomial on these inputs. Relations in \(\D\)
therefore hold in \(L_2(\nu)\) by density of continuous inputs.
The converse follows by \eqref{separate}, first on the same
inputs and then by density in \(X\). This gives faithful
representations \(\pi_u\). Reversal of words defines an
involution \(A\mapsto A^\dagger\) since it implements the
Hilbert space adjoint in these representations.

\smallskip\noindent\emph{Comparison of operator norms.}
Write \(p(A)=\sup_u\|\pi_u(A)\|\), finite by the bounds on
generators. For \(B=A^\dagger A\) and \(v\) continuous,
\[
         \|\pi_u(B)^n v\|_2^2
           =\int v(B^{2n}v)\,d\nu
           \le\|v\nu\|_Z\|v\|_X\|B\|_{X\to X}^{2n}.
\]
The spectral measure of \(v\) for the positive operator
\(\pi_u(B)\) gives no mass above \(\|B\|_{X\to X}\), since mass
above any strictly larger number would violate this estimate for
large \(n\). The corresponding spectral projection thus vanishes
on a dense set and hence on all of \(L_2(\nu)\). Therefore
\begin{equation}\label{spectral}
                    p(A)^2\le\|A^\dagger A\|_{X\to X}.
\end{equation}

\smallskip\noindent\emph{The reverse inequality.}
We show that each contraction for \(p\) is contractive on \(X\).
The representation used to test \(A\) will vary along a path.
Suppose \(p(A)\le1\). For \(x\in X,\ \eps>0\) set
\[
       u_t=\big((1-t)x^2+t(Ax)^2+\eps^2 e^2\big)^{1/2},
                        \qquad 0\le t\le1 .
\]
These are elements of \(X\), by approximation by continuous
functions and the Lipschitz bound for the Euclidean norm of
three coordinates. The path is continuous up to the endpoints.
In the interior it has norm derivative
\[
                 u_t'=\frac{(Ax)^2-x^2}{2u_t}.
\]
Indeed on a compact subinterval of \((0,1)\) we have
\(u_s\ge c(|x|+|Ax|)\) for some \(c>0\). The absolute scalar
second derivative is bounded by
\[
         \frac{((Ax)^2-x^2)^2}{4u_s^3}\le C(|x|+|Ax|).
\]
Thus difference quotients for increments \(h,k\) differ in
modulus by at most \(C(|h|+|k|)(|x|+|Ax|)\). These inequalities
hold in the lattice by continuous approximation, and the limit
in \(X\) has the indicated formula in each dual measure by
convergence in its \(L_1\) space. For each \(0<t<1\) the bounds
\[
       |x|\le (1-t)^{-1/2}u_t,\qquad |Ax|\le t^{-1/2}u_t
\]
put both restrictions in \(\mathcal C_{u_t}\). Thus \(Ax=\pi_{u_t}(A)x\)
on this band. G\^ateaux differentiability and the Lipschitz bound
for the norm yield
\begin{equation}\label{path}
 \frac{d}{dt}\|u_t\|_X=j(u_t)(u_t')
   =\frac12\int\big((Ax)^2-x^2\big)\,d\nu_{u_t}\le0 ,
\end{equation}
since \(p(A)\le1\). Only the derivative of the norm at \(u_t\)
is used in \eqref{path}. In particular the measure
\(\nu_{u_t}\) is fixed when we evaluate \(j(u_t)\) on the
derivative. By continuity at the endpoints,
\(\|u_1\|_X\le\|u_0\|_X\). Letting \(\eps\) decrease to zero
proves \(\|Ax\|_X\le\|x\|_X\). By homogeneity,
\(\|A\|_{X\to X}\le p(A)\) for every \(A\). Using this also for
\(A^\dagger\), with \(p(A^\dagger)=p(A)\), we obtain from
\eqref{spectral}
\[
 p(A)^2\le\|A^\dagger A\|_{X\to X}
 \le\|A^\dagger\|_{X\to X}\|A\|_{X\to X}
 \le p(A)\|A\|_{X\to X}\le p(A)^2 .
\]

\smallskip\noindent\emph{Passage to the closure.}
The chain gives \(\|A\|_{X\to X}=p(A)\) when \(p(A)>0\),
and the zero case follows from faithfulness.
The direct sum representation therefore realizes the closure
as a real \(C^*\)-algebra. Each extended \(\pi_u\) is still
faithful. On continuous inputs the two limits in \(X\) and
\(L_2(\nu_u)\) agree in \(L_1(\nu_u)\), so vanishing in this
representation forces vanishing on continuous inputs in \(X\)
by \eqref{separate}. Finally, if the norm of \(A^\dagger A\)
in this representation were smaller than its norm in the
direct sum, a continuous real function vanishing up to the
first norm and positive at the second would yield a nonzero
kernel element by polynomial approximation. Thus every
representation in the statement is isometric.
\end{proof}

\section{Recovering the original norm}\label{recovery}

We have identified the operator norm. It remains to identify
the vector norm. We will use the following approximation twice,
first to rule out nonscalar operators in the commutant and then
to realize a given continuous function as the image of \(e\)
with a prescribed bound on the operator norm.

We give the real form of the density argument of Kaplansky
\cite{Kap} to specify the norm control used below.
\Needspace{7\baselineskip}
\begin{lem}\label{kap}
Let \(\B\) be a norm-closed unital self-adjoint real algebra
on a real Hilbert space \(H\). For \(R\in\B''\), finitely many
\(v_i\in H\) and \(\eps>0\), there is \(A\in\B\) with
\(\|A\|\le\|R\|\) and \(\|(A-R)v_i\|<\eps\) for every \(i\).
In this section primes on operator algebras denote commutants
in the real operator algebra.
\end{lem}
\begin{proof}
\emph{Step 1. Simultaneous approximation.}
We first omit the norm bound. The orthogonal projection onto the
closure of \(\{(Av_i)_i:A\in\B\}\) commutes with the diagonal
action of \(\B\), since \(\B\) is self-adjoint. Its matrix entries
belong to \(\B'\). It therefore commutes with the diagonal action
of \(R\), and since it fixes \((v_i)_i\), it also fixes
\((Rv_i)_i\). For self-adjoint \(R\), taking self-adjoint parts
gives weak operator approximation by self-adjoint elements.
On any finite list the image tuples form a real linear space
whose weak and norm closures agree. This gives strong approximation
by self-adjoint elements.

\Needspace{4\baselineskip}
\smallskip\noindent\emph{Step 2. Keeping the norm bound.}
If \(R\) is a self-adjoint contraction, put
\(D=R(I+(I-R^2)^{1/2})^{-1}\in\B''\).
For a self-adjoint net \(D_j\in\B\) tending strongly to \(D\),
the contractions
\[
 2D_j(I+D_j^2)^{-1}=(D_j-iI)^{-1}+(D_j+iI)^{-1}
\]
belong to \(\B\) by real polynomial approximation and converge
strongly to \(2D(I+D^2)^{-1}=R\). On the complexification the
resolvent identity bounds each error at \(w\) by
\(\|(D-D_j)(D\pm iI)^{-1}w\|\). No uniform bound on the initial
net is needed. For arbitrary contractions use the self-adjoint
matrix with off-diagonal entries \(R,R^*\) and zero diagonal
in the bicommutant of \(M_2(\B)\). Indeed the commutant consists
of repeated diagonal entries from \(\B'\). Take the upper right
entry of the approximation and conclude by scaling.
\end{proof}

\Needspace{6\baselineskip}
\pdfbookmark[2]{Proof of Theorem A}{proofA}
\begin{proof}[Proof of Theorem A]
Apply Proposition~\ref{algebra} with \(u=e\), so that
\(\nu_e=m=j(e)\) is a probability. We have compatible inclusions
\[
      C(K,\R)\subset X\subset L_1(m;\R)
\]
with the second contractive and injective by strict positivity.
Write \(H=L_2(m;\R)\), \(\B\) for the represented closed algebra
on \(H\), and \(\pi\) for its inverse representation on \(X\).
In particular \(\pi(A)e=Ae\) in \(L_1(m)\) for every \(A\in\B\).

\smallskip\noindent\textit{The commutant.}
Any \(S\in\B'\) satisfies \(Sh=h\,Se\) for continuous \(h\).
Since
\(\int h^2|Se|^2\,dm\le\|S\|^2\int h^2\,dm\),
testing on square roots gives \(|Se|\le\|S\|\) a.e.
Thus \(S\) is multiplication by \(Se\) on \(H\).
The sets whose cuts commute with \(\B\) form a complete
\(\sigma\)-algebra \(\mathcal E\) modulo null sets, by strong
convergence of increasing sequences of cuts. Moreover
\[
             \B'=\{M_f:f\in L_\infty(\mathcal E;\R)\}.
\]
Indeed, sublevel projections of each multiplier in the commutant
also belong to it by continuous approximation and strong limits.
The converse follows by uniform approximation. Write \(E\) for
conditional expectation onto \(\mathcal E\) and
\(\rho(v)=(E|v|^2)^{1/2}\) for \(v\in H\).

\smallskip\noindent\textit{Summable corrections.}
Suppose \(D\in\mathcal E\) has measure \(p\in(0,1)\).
We will construct a nonzero \(v\in\B e\) vanishing on a
positive-measure subset of \(D\) in \(\mathcal E\). The commutant
then forces its entire orbit to vanish there. At each step we
control two quantities separately, the operator norm spent on a
correction and the measure of the part of \(D\) we discard.
Choose \(\delta_n>0\), \(n\ge0\), with
\(\sum_n\delta_n<(1-p)/4\). Choose \(v_0\) continuous so close
to \(\id_{K\setminus D}\) in \(H\) that
\[
          \int v_0\,dm>(1-p)/2,\qquad
          \int_D |v_0|^2\,dm<\delta_0^2 p/4 .
\]
Then \(v_0=M_{v_0}e=\pi(M_{v_0})e\) and
\(D_0=D\cap\{\rho(v_0)\le\delta_0\}\) has measure at least \(3p/4\).
Indeed \(\delta_0^2m(D\setminus D_0)\le
\int_D\rho(v_0)^2\,dm=\int_D|v_0|^2\,dm\).

Given \(v_n\in\B e\) and \(D_n\in\mathcal E\) on which
\(\rho(v_n)\le\delta_n\), define \(R_n h=-\id_{D_n}v_n Eh\).
This commutes with \(\B'\) by the module property of conditional
expectation, and
\[
          \|R_n h\|_2^2=\int_{D_n}\rho(v_n)^2|Eh|^2\,dm
                   \le\delta_n^2\|h\|_2^2
\]
by monotone truncation of \(|Eh|^2\). Lemma~\ref{kap} supplies
\(A_n\in\B\) of norm at most \(\delta_n\) with
\[
              \|A_n e+\id_{D_n}v_n\|_2^2
                       <2^{-n-3}p\,\delta_{n+1}^2 .
\]
Set
\[
 v_{n+1}=v_n+A_n e,\qquad
 D_{n+1}=D_n\cap\{\rho(v_{n+1})\le\delta_{n+1}\}.
\]
Integrating \(\rho(v_{n+1})^2\) on \(D_n\) and using the error
bound gives
\[
 \delta_{n+1}^2m(D_n\setminus D_{n+1})
       \le\int_{D_n}|v_{n+1}|^2\,dm
       \le 2^{-n-3}p\,\delta_{n+1}^2 .
\]
Hence \(F=\bigcap_n D_n\) satisfies
\(m(F)\ge3p/4-p\sum_{n\ge0}2^{-n-3}=p/2\).

The operator \(B=M_{v_0}+\sum_n A_n\) belongs to \(\B\)
by norm convergence. The limit \(v=Be=\pi(B)e\) of \(v_n\)
in both spaces is nonzero since
\(\|v_0\|_X>(1-p)/2\) and the corrections cost less than
\((1-p)/4\). But \(\int_F|v_n|^2\,dm\le\delta_n^2\), so \(v=0\)
on \(F\). Every \(\pi(A)v=\pi(AB)e=Av\) also vanishes there,
since \(M_{\id_F}\in\B'\). Restriction to \(L_1(m|_F)\) is
continuous on \(X\) and does not kill \(e\), contradicting
density of \(\pi(\B)v\).

\smallskip\noindent\textit{Equality of norms.}
It follows that \(\B'\) consists of scalars and
\(\B''=\mathcal L(H)\). For nonzero continuous \(w\) approximate
the norm-one map \(h\mapsto\langle h,w/\|w\|_2\rangle e\) at
\(w\) by contractions \(A\in\B\). Since \(\pi(A)w=Aw\) by
compatibility at \(e\) for \(AM_w\), the bound
\(|\int Aw\,dm|\le\|w\|_X\) gives \(\|w\|_2\le\|w\|_X\).

For the reverse inequality we turn approximate interpolation
at \(e\) into exact interpolation by a norm convergent series.
For \(z\in H\) and \(0<r<1\), approximate
\(h\mapsto\langle h,e\rangle z\) at \(e\) by an element \(A\)
of norm at most \(\|z\|_2\) with error at most \(r\|z\|_2\).
When \(z=0\) take \(A=0\).
Start with \(z_0=w\), choose such an \(A_n\) at \(z_n\), and set
\(z_{n+1}=z_n-A_ne\). Then \(\|z_n\|_2\le r^n\|w\|_2\), so that
\(C=\sum_{n\ge0} A_n\) converges in \(\B\) and satisfies
\[
   Ce=w,\qquad \|\pi(C)\|=\|C\|\le\frac{\|w\|_2}{1-r}.
\]
Injectivity into \(L_1(m)\) gives \(\pi(C)e=w\) in \(X\).
Since \(\|e\|_X=1\), letting \(r\downarrow0\) proves
\(\|w\|_X\le\|w\|_2\). The two norms agree on the continuous
functions, dense in both spaces. The resulting linear isometry
of \(X\) onto \(L_2(m;\R)\) proves Theorem~A.
\end{proof}

\Needspace{12\baselineskip}
\subsection*{Application to equivalent lattice norms}\label{corproof}

\begin{proof}[Proof of the corollary]
Suppose an equivalent lattice norm \(\|\cdot\|_0\) on real
\(L_p[0,1]\) were transitive. By equivalence there are constants
\(0<a\le b<\infty\) with \(a\|v\|_p\le\|v\|_0\le b\|v\|_p\)
for every \(v\). For disjoint \(x,y\) we have
\(|x+y|=|x-y|\). Hence \(\|x+y\|_0=\|x-y\|_0\) and Theorem~A
gives \(\|x+y\|_0^2=\|x\|_0^2+\|y\|_0^2\).

For each \(n\), partition the interval into \(n\) sets \(E_i\)
of measure \(1/n\) and put \(x_i=n^{1/p}\id_{E_i}\).
Each \(x_i\) has \(L_p\)-norm one. Repeated use of the disjoint
sum identity gives
\[
 a\sqrt n\le
 \Big\|\sum_{i=1}^n x_i\Big\|_0
 =\Big(\sum_{i=1}^n\|x_i\|_0^2\Big)^{1/2}
 \le b\sqrt n.
\]
The same sum is \(n^{1/p}\id_{[0,1]}\). Thus
\(n^{1/p-1/2}\|\id_{[0,1]}\|_0\) stays between \(a\) and \(b\)
for every \(n\), which forces \(p=2\).
\end{proof}

\section*{Funding}
Daniel Kmita was financed in part by the Coordena\c{c}\~ao de
Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) --
Finance Code 001. Carlos Lizama acknowledges support from the Agencia
Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through
Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT)
grant 1260057.

\section*{Declaration of competing interests}
The authors declare that they have no competing interests.

\section*{Declaration of generative AI and AI-assisted technologies
in the manuscript preparation process}
The authors used Astra 6.3 to develop the original mathematical
arguments, construct and check proofs, and prepare the manuscript.
Daniel Kmita and Carlos Lizama reviewed the original manuscript
in full and verified all its proofs. During revision the authors
used OpenAI Codex (GPT-6) to review the mathematics and literature,
expand the limiting arguments in Proposition~\ref{rect}, develop
the argument with disjoint open sets in Section~\ref{matrices},
and revise the exposition and typesetting. The authors take
responsibility for the mathematical content of the article.

\end{document}